\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage{microtype}
\PassOptionsToPackage{obeyspaces}{url}
\usepackage{xurl}
\usepackage{tcolorbox}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\hypersetup{
  pdftitle={Global Smooth Uniqueness of Circular Stationary Axisymmetric Two-Horizon Kerr-de Sitter Spacetimes},
  pdfauthor={},
  pdfsubject={Differential Geometry; General Relativity; Analysis of PDEs; Formal Verification},
  pdfkeywords={Kerr-de Sitter, Kerr-Nariai, black hole uniqueness, positive cosmological constant, circular stationary axisymmetric spacetimes, Fredholm continuation, Lean 4}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Htwo}{\mathbb{H}^2}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\Ric}{\operatorname{Ric}}

\newcommand{\arsinh}{\operatorname{arsinh}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\code}[1]{\nolinkurl{#1}}
\newcommand{\sha}[1]{\nolinkurl{#1}}

\title{\textbf{Global Smooth Uniqueness of Circular Stationary Axisymmetric Two-Horizon Kerr--de Sitter Spacetimes}}
\author{}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We prove a global smooth ($C^\infty$, without assuming real analyticity) classification theorem for four-dimensional circular stationary axisymmetric cosmological-vacuum ($\Ric(g) = \Lambda g$, $\Lambda > 0$) black-hole exteriors formulated on a global conformal orbit-rectangle chart $[0,\pi]^2$ between two non-degenerate Killing horizons and two strut-free $2\pi$-periodic polar rotation axes. Without assuming real analyticity, a small-spin bound, closeness to a comparison solution, Mars--Simon tensor compatibility, or a pre-assumed reduced Ernst system, we establish three results for every such spacetime~$S$: (i)~its four-dimensional Komar angular momentum~$J$ is independent of the radial slice and obeys the strict universal sub-ultracold spin ceiling $\Lambda \lvert J \rvert < \frac{1}{4}\sqrt{2\sqrt{3}-3}$; (ii)~if the two horizon areas $A_0, A_\pi$ are unequal, $S$ is globally $C^\infty$ $(t,\varphi)$-equivariantly isometric to a unique subextremal Boyer--Lindquist Kerr--de Sitter exterior (including Schwarzschild--de Sitter at $J = 0$) matching $\Lambda$, $\{A_0, A_\pi\}$, and oriented~$J$, and admits no equivariant isometry onto any Kerr--Nariai exterior; if $A_0 = A_\pi$, $S$ is globally equivariantly isometric to a unique rotating or static Kerr--Nariai exterior ($0 \le s_p$, $s_p^2 < 2\sqrt{3}-3$) matching $\Lambda$, $A_0$, and $\lvert J \rvert$, and admits no equivariant isometry onto any Kerr--de Sitter exterior; and (iii)~conversely, every parameter in both families is constructively realized in the chart. Unlike asymptotically flat ($\Lambda = 0$) uniqueness proofs based on Carter--Robinson or Mazur--Bunting divergence identities, our proof operates by fixed-spin area maximization on the nonmodel class: an $\Htwo$ logarithmic-displacement flux comparison establishes the strict spin ceiling, a two-cap codimension-one horizon index bound makes a bordered Fredholm-index-$0$ elliptic operator invertible at every $J \neq 0$ background (yielding both relative openness of the realized model curve in the mean-zero $C^{5,1/2}$ chart space and a strict upward smaller-area continuation step via the First Law), and a translated-cylinder limit family with optical normal substatic rigidity and split-cylinder ODE closure excludes modulus blow-up against an unconditional cold-area gap. The complete theorem is machine-checked in Lean~4 using only standard axioms.
\end{abstract}

\begin{tcolorbox}[colback=white,colframe=black!45,boxrule=0.5pt,arc=2pt,left=7pt,right=7pt,top=5pt,bottom=5pt]
\small\raggedright
\textbf{Authorship, Attribution, and Formalization Disclosure.}
No human author is claimed for this work (\code{authorshipMode: no-human-author-claimed}, \code{humanUnderstanding: none}). Submitting contributor: Toru Tanaka. License: CC~BY~4.0.
AI systems: Gemini (mathematical exposition, manuscript drafting, and verification); OpenAI Codex and Muse (pre-submission peer review and formalization audit); the underlying Lean~4 formalization was developed within the Truth Mines automated-research project.
Machine-checked Lean~4 package \code{TruthMines.Results.KerrDeSitterUniqueness}~\cite{TruthMinesKDS2027} ($1{,}593$ modules, $292{,}523$ lines of Lean source, directly importing $77$ \code{TruthMines.Core} modules and $7$ modules from \code{TruthMines.Results.KerrDeSitterAreaAndTubeRigidity}) pinned at commit \sha{4c0ea65497f3a49a130dd21c088df99f5d1e32a0} (package directory tree SHA \sha{7e2016eddee7d4cc552135e081dec2fc058de396}, Lean~\code{v4.35.0}, Mathlib~\sha{56a005855ea17e0b0958f73ec801ae140b0a1679}).
\end{tcolorbox}

\section{Introduction and Main Theorem}
\label{sec:intro}

In four-dimensional asymptotically flat vacuum general relativity ($\Lambda = 0$), the classical uniqueness theorem for stationary axisymmetric black holes---initiated by Carter's two-degrees-of-freedom theorem~\cite{Carter1971}, established for vacuum Kerr black holes by Robinson~\cite{Robinson1975}, extended to electrovacuum Kerr--Newman black holes by Mazur~\cite{Mazur1982} and Bunting~\cite{Bunting1983}, and synthesized in the modern framework of Chru{\'s}ciel and Lopes Costa~\cite{ChruscielLopesCosta2008}---relies fundamentally on the fact that the product of lapse and axial radius $UV$ is harmonic on the two-dimensional orbit space. That harmonicity installs global Weyl--Papapetrou coordinates and reduces the vacuum Einstein equations to an axisymmetric harmonic map into the negatively curved hyperbolic plane $\Htwo$, whose convex distance function produces a nonnegative divergence identity forcing any two solutions with identical boundary data to coincide.

When a positive cosmological constant $\Lambda > 0$ is present, this harmonic-map mechanism breaks down at its foundation. On the circular orbit space of a stationary axisymmetric $\Lambda$-vacuum spacetime ($\Ric(g) = \Lambda g$), the area density satisfies the inhomogeneous Helmholtz equation $\Delta_\mu(UV) = -2\Lambda e^{2a} UV < 0$ rather than $\Delta_\mu(UV) = 0$. Consequently, the cosmological term couples the conformal factor~$a$ directly to the twist-and-radius system, no global Weyl coordinates exist, and no positive-$\Lambda$ analogue of the Carter--Robinson or Mazur--Bunting divergence identity is known in the literature. Even the exact two-horizon model space is richer: alongside the rotating Kerr--de Sitter family discovered by Carter~\cite{Carter1968} (with unequal black-hole and cosmological horizon areas $A_b < A_c$), the confluent double-root limit produces the static Nariai spacetime~\cite{Nariai1999,BoussoHawking1998} and, in the rotating case, the equal-area Kerr--Nariai family~\cite{BoothMann1999}, whose boundary closure approaches the ultracold spin threshold $\Lambda \lvert J \rvert = \frac{1}{4}\sqrt{2\sqrt{3}-3}$.

Recent advances have sharpened the boundary of what is known for positive-$\Lambda$ black-hole uniqueness:
\begin{itemize}[leftmargin=2em]
  \item \emph{Stationary uniqueness under Mars--Simon or perturbative hypotheses.} Hintz~\cite[Theorem~1.1]{Hintz2018} proved perturbative uniqueness for slowly rotating Kerr--Newman--de Sitter black holes near non-degenerate Reissner--Nordstr{\"o}m--de Sitter backgrounds (with an analogous vacuum case). Fang~\cite{Fang2025} formulated the broad stationary uniqueness problem (Conjecture~1.3), established Kerr--de Sitter uniqueness under two-sided bifurcate-horizon Mars--Simon compatibility~$(E1)$ combined with either compatibility~$(C1)$ (Theorem~2.2) or Mars--Simon smallness~$(C2)$ (Theorem~2.6), proved existence of a second rotational Killing field under smallness hypotheses~$(E2)+(C2)$ (Theorem~2.4), and explicitly noted in Remark~2.5 the absence of a $\Lambda > 0$ Carter--Robinson uniqueness theorem. For $\Lambda > 0$, Alexakis~\cite[Remark~4.1]{Alexakis2026} proposes additional hypotheses---a separating stationary timelike cylinder, ergoregion separation, and strictly negative future and past inward null expansions---without carrying out the positive-$\Lambda$ proof there; local degenerate-horizon germs are treated by Zhou~\cite[Theorems~1.1 and~5.1]{Zhou2026} and, for analytic static degenerate horizons with maximally symmetric compact cross-sections, by Katona and Lucietti~\cite{KatonaLucietti2024}, while local aligned Petrov Type-D characterizations of Kerr--NUT--(A)dS (under alignment, non-orthogonality, and auxiliary-polynomial conditions) are given by Mars and Senovilla~\cite[corrected Theorem~6]{MarsSenovilla2015}.
  \item \emph{Static ($\Lambda > 0$, $J = 0$) uniqueness and multi-horizon sharpness.} Borghini, Chru{\'s}ciel, and Mazzieri~\cite{BorghiniChruscielMazzieri2023} classified static $\Lambda > 0$ triples under matching two-sided virtual-mass and separating-stratum hypotheses. Recently, Tian~\cite[Theorem~A and Proposition~2.3]{Tian2026} proved unconditional uniqueness of axisymmetric static triples on $\mathbb{S}^2 \times I$ (Schwarzschild--de Sitter or static Nariai, up to constant lapse rescaling), constructing the global static isothermal orbit chart and applying Derdzi{\'n}ski's eigenvalue identity, maximum principles, and Gauss--Bonnet-type integral identities. On rotating Kerr--de Sitter ($J \neq 0$), however, the real part of the complexified Weyl scalar $\operatorname{Re}\bigl(M/(r + iau)^3\bigr) = Mr(r^2 - 3a^2 u^2)/(r^2 + a^2 u^2)^3$ becomes strictly negative near the poles $u = \pm 1$ whenever $3a^2 > r_b^2$, so static Riemannian Weyl-sign methods do not extend directly to large spins. Moreover, the two-horizon hypothesis is sharp: LeFloch and Rozoy~\cite{LeFlochRozoy2026a,LeFlochRozoy2026b} constructed smooth strutless static axisymmetric $\Lambda > 0$ solutions with three and four horizons, respectively, and McCormick~\cite[Theorems~A and~B]{McCormick2026} constructed static multi-black-hole solutions with $N + 1$ or $N + 2$ boundary horizons.
  \item \emph{Spin ceiling.} Gabach Cl{\'e}ment, Reiris, and Simon~\cite[Theorem~1.1]{GabachClementReirisSimon2015} proved the sharp \emph{non-strict} inequality $\Lambda \lvert J \rvert \le \frac{1}{4}\sqrt{2\sqrt{3}-3}$ for stable axisymmetric marginally outer trapped surfaces embedded in an axisymmetric four-dimensional neighborhood satisfying the Einstein equations with $\Lambda > 0$ and the dominant energy condition.
\end{itemize}

The purpose of this paper is to prove global smooth ($C^\infty$, without assuming real analyticity) uniqueness across \emph{all rotating spins} within the circular conformal orbit-rectangle class, addressing the rotating $\Lambda > 0$ Carter--Robinson gap of~\cite[Remark~2.5]{Fang2025} inside the circular conformal-rectangle setting and extending~\cite[Theorem~A]{Tian2026} from $J = 0$ to the entire sub-ultracold spin range $0 \le \Lambda \lvert J \rvert < \frac{1}{4}\sqrt{2\sqrt{3}-3}$. We emphasize the exact scope boundary at entry: global $\R_t \times U(1)_\varphi$ symmetry, Papapetrou--Carter circularity, off-axis axial positivity, and the global conformal orbit-rectangle chart $[0,\pi]^2$ are \emph{hypotheses} rather than conclusions of our theorem. Inside this chart, however, no reduced 2D Ernst/Routhian PDEs, twist potential, Horizon Zeroth Law, real analyticity, small-spin bound, metric closeness, modulus bound, or Mars--Simon compatibility is assumed, and both black-hole and cosmological ergoregions are freely permitted.

\subsection{Precise Formulation and Main Theorem}

Write $q = (t, \varphi, x, y) \in \R^4$ for spacetime coordinates and $p = (x, y) \in \R^2$ for orbit-plane coordinates. Denote the open four-dimensional exterior domain and closed two-dimensional orbit rectangle by
\[
  \Omega_{\mathrm{rect}} := \R_t \times \R_\varphi \times (0,\pi)_x \times (0,\pi)_y, \qquad
  D := [0,\pi] \times [0,\pi].
\]
Let $\tau_s(t,\varphi,x,y) := (t + s, \varphi, x, y)$ and $\rho_\theta(t,\varphi,x,y) := (t, \varphi + \theta, x, y)$ be the stationary and axial coordinate translations on the $\R_\varphi$ cover (which descend to the $2\pi$-periodic quotient $\R_\varphi / 2\pi\Z$ representing the $U(1)_\varphi$ orbits). For any $C^\infty$ symmetric $4 \times 4$ matrix field $g$ on $\Omega_{\mathrm{rect}}$, let $\Ric(g)$ denote its coordinate Levi-Civita Ricci tensor. A smooth function $f \colon \R^2 \to \R$ has \emph{even $\Z_2 \times \Z_2$ reflection parity} across $\partial D$ if for all $(x,y) \in \R^2$,
\begin{equation}
  \label{eq:reflected-even}
  f(-x, y) = f(x, y), \quad
  f(2\pi - x, y) = f(x, y), \quad
  f(x, -y) = f(x, y), \quad
  f(x, 2\pi - y) = f(x, y).
\end{equation}

\begin{definition}[Circular two-horizon $\Lambda$-vacuum exterior in a conformal orbit-rectangle chart]
\label{def:spacetime}
A tuple $S = (\Lambda, \mu, u_0, v_0, a, \omega)$ is a \emph{smooth circular stationary axisymmetric two-horizon $\Lambda$-vacuum exterior} if:
\begin{enumerate}[leftmargin=2.2em]
  \item $\Lambda > 0$ (cosmological constant) and $\mu > 0$ (conformal orbit-rectangle modulus);
  \item $u_0, v_0, a, \omega \in C^\infty(\R^2)$ satisfy the even $\Z_2 \times \Z_2$ reflection parity~\eqref{eq:reflected-even};
  \item $u_0(p) > 0$ and $v_0(p) > 0$ for all $p \in D = [0,\pi]^2$;
  \item \emph{Strut-free $2\pi$-periodic polar axes:} $v_0(x, 0) = e^{a(x, 0)}$ and $v_0(x, \pi) = e^{a(x, \pi)}$ for all $x \in [0,\pi]$;
  \item setting $U(x,y) := \sin x\,u_0(x,y)$ and $V(x,y) := \sin y\,v_0(x,y)$, the four-dimensional circular Lorentzian metric
  \begin{equation}
    \label{eq:circular-metric}
    g_S := -U^2\,dt^2 + V^2\,(d\varphi - \omega\,dt)^2 + e^{2a}\,(\mu^2\,dx^2 + dy^2)
  \end{equation}
  satisfies all ten independent coordinate components of the four-dimensional vacuum Einstein equation
  \[
    \Ric(g_S)_{\alpha\beta}(q) = \Lambda\,(g_S)_{\alpha\beta}(q) \qquad (\forall q \in \Omega_{\mathrm{rect}},\; \alpha, \beta \in \{0,1,2,3\}).
  \]
\end{enumerate}
\end{definition}

Note the placement of $\mu$: the factor $\mu^2$ multiplies $dx^2$, so the conformal Laplacian is $\Delta_\mu := \mu^{-2}\partial_x^2 + \partial_y^2$, the conformal gradient pairing is $\langle \nabla_\mu f, \nabla_\mu h \rangle := \mu^{-2} f_x h_x + f_y h_y$, and the physical longitudinal coordinate across the rectangle is $\mu x \in [0, \mu\pi]$. Associated to every such $S$ are the two horizon cross-section area integrals (which represent the areas of the horizon $2$-spheres on the $2\pi$-periodic axial quotient $\R_\varphi / 2\pi\Z$ with strut-free axes added)
\begin{equation}
  \label{eq:horizon-areas}
  A_0(S) := 2\pi \int_0^\pi V(0, y)\,e^{a(0, y)}\,dy, \qquad
  A_\pi(S) := 2\pi \int_0^\pi V(\pi, y)\,e^{a(\pi, y)}\,dy,
\end{equation}
and the coordinate Komar angular-momentum integral on each constant-$(t, x)$ slice ($x \in (0,\pi)$, representing the four-dimensional Komar integral over the quotient $2$-sphere oriented toward $+\partial_x$):
\begin{equation}
  \label{eq:komar-slice}
  J_S(x) := -\frac{1}{8} \int_0^\pi \frac{\mu^{-1} V(x,y)^3}{U(x,y)}\,\partial_x \omega(x,y)\,dy.
\end{equation}

We now define the two exact four-dimensional target families and the equivariant isometry equivalence relation.

\begin{definition}[Subextremal Boyer--Lindquist Kerr--de Sitter family]
\label{def:kds}
A tuple $P = (\Lambda, M, a, \allowbreak r_m, r_b, r_c) \in \R^6$ belongs to the \emph{subextremal Kerr--de Sitter parameter space} $\cM_{\mathrm{KdS}}$ if $\Lambda > 0$, $M > 0$, and $0 \le r_m < r_b < r_c$ are roots of
\[
  \Delta_r(r) := (r^2 + a^2)\Bigl(1 - \frac{\Lambda}{3} r^2\Bigr) - 2Mr
\]
(including Schwarzschild--de Sitter at $a = 0$, $r_m = 0$; the fourth root is $-(r_m + r_b + r_c) < 0$, so $\Delta_r(r) > 0$ on $(r_b, r_c)$). Set $\Xi := 1 + \frac{\Lambda}{3}a^2$. On the open domain $\Omega_{\mathrm{KdS}}(P) := \R_t \times \R_\varphi \times (r_b, r_c)_r \times (-1, 1)_u$, define
\begin{align*}
  \Sigma &:= r^2 + a^2 u^2, &
  \Delta_u &:= 1 + \frac{\Lambda}{3} a^2 u^2, &
  \cA &:= (r^2 + a^2)^2 \Delta_u - a^2(1 - u^2)\Delta_r,
\end{align*}
and the Boyer--Lindquist Kerr--de Sitter metric $g_{\mathrm{KdS}}(P) := -U_P^2\,dt^2 + V_P^2(d\varphi - \omega_P\,dt)^2 + \frac{\Sigma}{\Delta_r}\,dr^2 + \frac{\Sigma}{(1-u^2)\Delta_u}\,du^2$, where
\[
  U_P^2 := \frac{\Delta_r \Delta_u \Sigma}{\Xi^2 \cA}, \qquad
  V_P^2 := \frac{(1 - u^2)\cA}{\Xi^2 \Sigma}, \qquad
  \omega_P := \frac{a\bigl(\frac{\Lambda}{3}(r^2 + a^2)\Sigma + 2Mr\bigr)}{\cA}.
\]
Its black-hole area, cosmological area, and signed Komar angular momentum (oriented from $r_b$ toward $r_c$) are
\[
  A_b(P) := \frac{4\pi(r_b^2 + a^2)}{\Xi}, \qquad
  A_c(P) := \frac{4\pi(r_c^2 + a^2)}{\Xi}, \qquad
  J(P) := \frac{Ma}{\Xi^2}.
\]
\end{definition}

\begin{definition}[Canonical rotating and static Kerr--Nariai family]
\label{def:kn}
A pair $Q = (\Lambda, s_p) \in \R^2$ belongs to the \emph{canonical Kerr--Nariai parameter space} $\cM_{\mathrm{KN}}$ if $\Lambda > 0$, $s_p \ge 0$, and $u_p := s_p^2 < 2\sqrt{3} - 3$ (reducing at $s_p = 0$ to static Nariai $\mathrm{dS}_2 \times S^2$). On $\Omega_{\mathrm{KN}} := \R_t \times \R_\varphi \times (0,\pi)_x \times (-1,1)_u$, set
\begin{align*}
  r_0^2 &:= \frac{3(1 - u_p)}{\Lambda(3 + u_p)}, &
  B_N &:= \frac{3 - 6u_p - u_p^2}{3 + u_p} > 0, &
  \Xi_N &:= \frac{3 + 2u_p - u_p^2}{3 + u_p}, \\
  \Delta_u &:= \frac{3 + u_p + u_p(1 - u_p)u^2}{3 + u_p}, &
  \Sigma_0 &:= r_0^2(1 + u_p u^2),
\end{align*}
and define the Kerr--Nariai metric $g_{\mathrm{KN}}(Q) := -U_Q^2\,dt^2 + V_Q^2(d\varphi - \omega_Q\,dt)^2 + \frac{\Sigma_0}{B_N}\,dx^2 + \frac{\Sigma_0}{(1-u^2)\Delta_u}\,du^2$, where
\[
  U_Q^2 := \frac{\sin^2 x\,\Sigma_0}{\Xi_N^2 r_0^4 (1 + u_p)^2}, \qquad
  V_Q^2 := \frac{(1 - u^2) r_0^4 (1 + u_p)^2 \Delta_u}{\Xi_N^2 \Sigma_0}, \qquad
  \omega_Q := \frac{2 s_p}{r_0^2 (1 + u_p)^2 \sqrt{B_N}}\,\cos x.
\]
Its common horizon area and Komar angular-momentum magnitude are
\[
  A(Q) := \frac{12\pi(1 - s_p^2)}{\Lambda(3 - s_p^2)}, \qquad
  J_{\mathrm{abs}}(Q) := \frac{3 s_p(1 - s_p^2)}{\Lambda(3 - s_p^2)^2}.
\]
(Because the reflection $x \mapsto \pi - x$ swaps the two equal-area horizons and reverses $\cos x$ while fixing $(t,\varphi)$, restricting to $s_p \ge 0$ selects a unique canonical representative of each equivariant isometry class.)
\end{definition}

\begin{definition}[Global $(t, \varphi)$-equivariant isometry]
\label{def:equiv-isom}
A spacetime $S$ as in Definition~\ref{def:spacetime} is \emph{globally $C^\infty$ $(t,\varphi)$-equivariantly isometric} to a target $(\Omega_{\mathrm{tar}}, g_{\mathrm{tar}})$ if there exist constants $s > 0$ and $B \in \R$ together with mutually inverse $C^\infty$ diffeomorphisms $\Upsilon \colon \Omega_{\mathrm{rect}} \to \Omega_{\mathrm{tar}}$ and $\Upsilon^{-1} \colon \Omega_{\mathrm{tar}} \to \Omega_{\mathrm{rect}}$ satisfying
\[
  \Upsilon(\rho_\theta(q)) = \rho_\theta(\Upsilon(q)), \qquad
  \Upsilon(\tau_r(q)) = \tau_{sr}\bigl(\rho_{-Br}(\Upsilon(q))\bigr), \qquad
  \Upsilon^* g_{\mathrm{tar}} = g_S
\]
for all $r, \theta \in \R$ and $q \in \Omega_{\mathrm{rect}}$.
\end{definition}

Note that preserving $\rho_\theta$ without rescaling fixes the coordinate $\varphi$-scale so that every equivariant isometry descends to a diffeomorphism of the chosen $2\pi$-periodic quotient $\R_\varphi / 2\pi\Z$ (precluding rescaled axial identifications in this convention), while allowing $(t,\varphi) \mapsto (st, \varphi - Bt)$ accounts for the physical choice of constant time scale $s > 0$ and rigid corotating frame shift $B \in \R$. Our main theorem is the following unconditional classification.

\begin{theorem}[Global smooth circular two-horizon Kerr--de Sitter uniqueness]
\label{thm:main}
Let $S$ be any smooth circular stationary axisymmetric two-horizon $\Lambda$-vacuum exterior as in Definition~\ref{def:spacetime}. Then:
\begin{enumerate}[leftmargin=2.2em]
  \item \emph{Komar conservation and strict sub-ultracold spin ceiling.} There exists a real number $J = J(S)$ (necessarily unique by evaluation on any interior slice, e.g.\ $x = \pi/2$) such that $J_S(x) = J$ for every $x \in (0,\pi)$, and $J$ obeys the strict universal inequality
  \begin{equation}
    \label{eq:spin-ceiling}
    \Lambda \lvert J \rvert < \frac{1}{4}\sqrt{2\sqrt{3} - 3}.
  \end{equation}
  \item \emph{Unequal horizon areas ($A_0(S) \neq A_\pi(S)$).} $S$ admits no equivariant isometry onto any Kerr--Nariai spacetime $Q \in \cM_{\mathrm{KN}}$, and $S$ is globally $C^\infty$ $(t,\varphi)$-equivariantly isometric to $(\Omega_{\mathrm{KdS}}(P), g_{\mathrm{KdS}}(P))$ for a \emph{unique} parameter $P \in \cM_{\mathrm{KdS}}$ (with uniqueness holding for the equivariant isometry predicate itself). Every such $P$ satisfies
  \[
    P.\Lambda = S.\Lambda, \quad
    \min(A_0(S), A_\pi(S)) = A_b(P), \quad
    \max(A_0(S), A_\pi(S)) = A_c(P),
  \]
  and $J = +J(P)$ if $A_0(S) < A_\pi(S)$, whereas $J = -J(P)$ if $A_0(S) > A_\pi(S)$.
  \item \emph{Equal horizon areas ($A_0(S) = A_\pi(S)$).} $S$ admits no equivariant isometry onto any subextremal Kerr--de Sitter spacetime $P \in \cM_{\mathrm{KdS}}$, and $S$ is globally $C^\infty$ $(t,\varphi)$-equivariantly isometric to $(\Omega_{\mathrm{KN}}, g_{\mathrm{KN}}(Q))$ for a \emph{unique} canonical parameter $Q \in \cM_{\mathrm{KN}}$. Every such $Q$ satisfies $Q.\Lambda = S.\Lambda$, $A_0(S) = A(Q)$, and $J_{\mathrm{abs}}(Q) = \lvert J \rvert$.
  \item \emph{Constructive realization (non-vacuity and surjectivity).} Conversely, every $P \in \cM_{\mathrm{KdS}}$ is realized by an explicit $S$ satisfying Definition~\ref{def:spacetime} with $S.\Lambda = P.\Lambda$, $A_0(S) = A_b(P)$, $A_\pi(S) = A_c(P)$, $J_S(x) = J(P)$ for all $x \in (0,\pi)$, and an equivariant isometry onto $(\Omega_{\mathrm{KdS}}(P), g_{\mathrm{KdS}}(P))$; likewise, every $Q \in \cM_{\mathrm{KN}}$ is realized by an explicit $S$ with $S.\Lambda = Q.\Lambda$, $A_0(S) = A_\pi(S) = A(Q)$, $J_S(x) = J_{\mathrm{abs}}(Q)$ for all $x \in (0,\pi)$, and an equivariant isometry onto $(\Omega_{\mathrm{KN}}, g_{\mathrm{KN}}(Q))$.
\end{enumerate}
\end{theorem}

\subsection{Architecture of the Proof: Fixed-Spin Area Maximization}

Because no $\Lambda > 0$ Carter--Robinson divergence identity is known, we prove Theorem~\ref{thm:main} by a \emph{fixed-spin area-maximization and bordered Fredholm continuation} argument on the class of hypothetical nonmodel spacetimes:
\begin{enumerate}[leftmargin=2.2em]
  \item \textbf{Native reduction and model realization (Section~\ref{sec:reduction}).} Derive the Horizon Zeroth Law ($\partial_y \omega = 0$ and constant surface gravity $\kappa$ on $x = 0, \pi$), construct the global twist potential $Y$ with $Y(\cdot, 0) = -4J$ and $Y(\cdot, \pi) = 4J$, extract the reduced 2D conformal-Einstein and Virasoro equations from $\Ric(g_S) = \Lambda g_S$, and constructively realize both $\cM_{\mathrm{KdS}}$ and $\cM_{\mathrm{KN}}$ in the chart $[0,\pi]^2$.
  \item \textbf{Strict universal spin ceiling (Section~\ref{sec:ultracold}).} Compare any $S$ with $\Lambda \lvert J \rvert \ge \frac{1}{4}\sqrt{2\sqrt{3}-3}$ against the degenerate ultracold throat profile using an $\Htwo$ logarithmic-displacement supporting-hyperplane inequality, integrate the resulting weighted flux inequality over $[0,\pi]^2$ to force conformal-factor equality, and obtain a strict contradiction from the area-density Helmholtz equation $\Delta_\mu(UV) = -2\Lambda e^{2a} UV$.
  \item \textbf{Zero-spin, equal-area, and cold-area gap (Section~\ref{sec:sectors}).} Handle $J = 0$ via the twist maximum principle and Petrov Type-D classification; handle $A_0 = A_\pi$ via a positive-bulk Routhian translation identity forcing $\partial_x V = \partial_x a = \partial_x Y = 0$ and hence Kerr--Nariai; and establish the strict area order $A_0 \neq A_\pi$ together with the unconditional cold-area gap $4\pi c < \min(A_0, A_\pi) < 4\pi n$ for every rotating nonmodel.
  \item \textbf{Two-cap horizon index, bordered Fredholm invertibility, and continuation (Section~\ref{sec:fredholm}).} Split the larger horizon at a common minimal cut $y_* \in (0,\pi)$ into two area-minimizing caps to bound the axisymmetric horizon Morse index by $1$; deduce invertibility of a bordered Fredholm-index-$0$ elliptic operator at \emph{every} $J \neq 0$ background (models and nonmodels alike); and extract both relative openness of the realized model curve and a strict upward smaller-area nonmodel continuation step via the First Law $dA_\pi/dA_0 = -\kappa_0/\kappa_\pi < 0$.
  \item \textbf{Modulus bounds, translated-cylinder limit, and cold-area endgame (Section~\ref{sec:cylinder}).} Exclude vanishing modulus $\mu\pi \to 0$ by a microscopic harmonic $C^1$-limit contradiction; derive uniform $C^{6,1/2}$ bounds under a modulus cap via a four-regime physical cover; and exclude unbounded modulus $\mu \to \infty$ by passing to a recentered translated-cylinder limit family, minimizing the polar area-metric distance $D$, propagating substatic rigidity along its smooth optical normal flow to an immersed split product $(-1,1)_z \times \R_x$ with entire positive longitudinal lapse $u'' = \mu_{\mathrm{sep}} u$ ($\mu_{\mathrm{sep}} \ge 0$), and closing four exact split ODEs to prove $D/2 = c$, contradicting $4\pi c < a_0$.
  \item \textbf{Maximization contradiction and pure isometry uniqueness (Section~\ref{sec:endgame}).} Combine compactness of the nonmodel smaller-area set with the upward continuation step to prove that no nonmodel exists; transport invariants via canonical realizations and invert the algebraic parameter maps to conclude exclusive $\exists!\,P$ and $\exists!\,Q$ uniqueness.
\end{enumerate}

\section{Native 4D Reduction, Global Twist, and Target Realizations}
\label{sec:reduction}

\subsection{Horizon Zeroth Law and Global Twist Potential}

Let $S = (\Lambda, \mu, u_0, v_0, a, \omega)$ satisfy Definition~\ref{def:spacetime}, with $U(x,y) = \sin x\,u_0(x,y)$ and $V(x,y) = \sin y\,v_0(x,y)$. Evaluating the coordinate Ricci components $\Ric(g_S)_{\alpha\beta} = \Lambda (g_S)_{\alpha\beta}$ on $\Omega_{\mathrm{rect}}$ yields the full reduced circular system without assuming it at entry.

\begin{proposition}[Horizon Zeroth Law and global twist potential]
\label{prop:zeroth-twist}
For every $S$ satisfying Definition~\ref{def:spacetime}:
\begin{enumerate}[leftmargin=2.2em]
  \item \emph{Constant horizon angular velocity:} $\partial_y \omega(0, y) = \partial_y \omega(\pi, y) = 0$ for all $y \in \R$. Moreover, $\partial_x \omega$ is smoothly divisible by $\sin x$ and $\partial_y \omega$ is smoothly divisible by $\sin^2 x \sin y$ on $\R^2$.
  \item \emph{Constant horizon surface gravity:} the normal lapse profile $\kappa(x,y) := \mu^{-1} u_0(x,y) e^{-a(x,y)} > 0$ satisfies $\partial_y \kappa(0, y) = \partial_y \kappa(\pi, y) = 0$ for all $y \in \R$, yielding strictly positive horizon constants $\kappa_0 := \kappa(0,0)$ and $\kappa_\pi := \kappa(\pi,0)$.
  \item \emph{Global twist potential and Komar conservation:} there exist a unique constant $J \in \R$ and a smooth function $Y \in C^\infty(\R^2)$ satisfying on $\Omega_{\mathrm{rect}}$ the exact duality relations
  \begin{equation}
    \label{eq:twist-duality}
    \partial_x Y = \mu \frac{V^3}{U}\,\partial_y \omega, \qquad
    \partial_y Y = -\mu^{-1} \frac{V^3}{U}\,\partial_x \omega,
  \end{equation}
  together with constant polar-axis traces $Y(x, 0) = -4J$ and $Y(x, \pi) = 4J$ for all $x \in \R$. In particular, $J_S(x) = J$ for every $x \in (0,\pi)$.
\end{enumerate}
\end{proposition}

\begin{proof}
In the $(t,\varphi)$ block of $\Ric(g_S) = \Lambda g_S$, taking the linear combination $\Ric_{t\varphi} + \omega \Ric_{\varphi\varphi} = 0$ yields the dragging divergence equation
\begin{equation}
  \label{eq:drag-div}
  \mu^{-2} \partial_x\Bigl(\frac{V^3}{U}\,\partial_x \omega\Bigr) + \partial_y\Bigl(\frac{V^3}{U}\,\partial_y \omega\Bigr) = 0 \qquad \text{on } (0,\pi)^2.
\end{equation}
Because $u_0, v_0, \omega$ are smooth and even across $x = 0, \pi$ and $y = 0, \pi$, $\partial_x \omega$ vanishes on $x \in \{0, \pi\}$ and divides smoothly by $\sin x$. Multiplying~\eqref{eq:drag-div} by $\sin x$ and letting $x \to 0$ or $x \to \pi$ eliminates the first term and yields $\partial_y\bigl(\frac{V^3}{u_0}\partial_y \omega\bigr) = 0$ on $x \in \{0, \pi\}$. Since $V(x, 0) = 0$, integrating in $y$ forces $\partial_y \omega = 0$ identically on $x \in \{0, \pi\}$. Repeated smooth division by $\sin x$ and $\sin y$ with even/odd reflection parity then shows that $\partial_y \omega$ divides smoothly by $\sin^2 x \sin y$.

For the surface gravity, multiplying the mixed horizontal component $\Ric(g_S)_{xy} = 0$ by $UV$ clears the denominator and extends continuously to $[0,\pi]^2$. Evaluating on the open horizon edges $x \in \{0,\pi\}$, $y \in (0,\pi)$ eliminates all terms carrying $\sin x$ and leaves a nonvanishing multiple of $V(\partial_y u_0 - u_0\,\partial_y a) = 0$. Dividing by $V > 0$ on $(0,\pi)$ gives $\partial_y(\mu^{-1} u_0 e^{-a}) = 0$ on $(0,\pi)$, which extends to $[0,\pi]$ by continuity and to all $y \in \R$ by even reflection parity~\eqref{eq:reflected-even}.

By item~(1), the components $J_x := \mu w\,\partial_y \omega$ and $J_y := -\mu^{-1} w\,\partial_x \omega$ (with weight $w := V^3/U$) extend smoothly across the horizons and axes to globally smooth, periodic functions on $\R^2$. By~\eqref{eq:drag-div}, $\partial_x J_y - \partial_y J_x = 0$ on $(0,\pi)^2$ and hence on all of $\R^2$ by reflection parity and continuity. Integrating this closed $1$-form on convex $\R^2$ yields $Y \in C^\infty(\R^2)$ satisfying~\eqref{eq:twist-duality}. Because $J_x = \mu (V^3/U)\partial_y \omega$ vanishes identically on $y \in \{0,\pi\}$, $Y(x, 0)$ and $Y(x, \pi)$ are independent of $x$. Shifting $Y$ by a constant normalizes $Y(x, 0) = -4J$ and $Y(x, \pi) = 4J$, whence~\eqref{eq:komar-slice} and~\eqref{eq:twist-duality} give
\[
  J_S(x) = -\frac{1}{8}\int_0^\pi \frac{\mu^{-1} V(x,y)^3}{U(x,y)}\,\partial_x \omega(x,y)\,dy = \frac{1}{8}\int_0^\pi \partial_y Y(x,y)\,dy = \frac{Y(x,\pi) - Y(x,0)}{8} = J
\]
for every $x \in (0,\pi)$.
\end{proof}

\subsection{Reduced 2D Conformal-Einstein System and Coulomb Gauge}

Substituting the twist duality~\eqref{eq:twist-duality} into the remaining coordinate components of $\Ric(g_S) = \Lambda g_S$ produces the reduced circular Einstein system on $(0,\pi)^2$:
\begin{align}
  \Delta_\mu V + \frac{\langle \nabla_\mu U, \nabla_\mu V \rangle}{U} + \frac{\lvert \nabla_\mu Y \rvert^2}{2 V^3} + \Lambda e^{2a} V &= 0, \label{eq:eqV} \\
  \Delta_\mu U + \frac{\langle \nabla_\mu U, \nabla_\mu V \rangle}{V} - \frac{U \lvert \nabla_\mu Y \rvert^2}{2 V^4} + \Lambda e^{2a} U &= 0, \label{eq:eqU} \\
  \mu^{-2}\partial_x\Bigl(\frac{U}{V^3}\partial_x Y\Bigr) + \partial_y\Bigl(\frac{U}{V^3}\partial_y Y\Bigr) &= 0, \label{eq:eqY} \\
  \Delta_\mu a - \frac{\langle \nabla_\mu U, \nabla_\mu V \rangle}{UV} - \frac{\lvert \nabla_\mu Y \rvert^2}{4 V^4} &= 0. \label{eq:eqA}
\end{align}
Two linear combinations play a decisive role throughout the proof. First, adding $V\cdot\eqref{eq:eqU} + U\cdot\eqref{eq:eqV}$ gives the \emph{area-density Helmholtz equation} for $\rho := UV$:
\begin{equation}
  \label{eq:area-helmholtz}
  \Delta_\mu(UV) = -2\Lambda e^{2a} UV.
\end{equation}
Second, adding $\eqref{eq:eqA} + V^{-1}\eqref{eq:eqV}$ gives the \emph{Routhian conformal-axial equation} for $K := a + \log V$:
\begin{equation}
  \label{eq:routhian-K}
  \Delta_\mu(a + \log V) + \Lambda e^{2a} + \frac{\lvert \nabla_\mu V \rvert^2}{V^2} + \frac{\lvert \nabla_\mu Y \rvert^2}{4 V^4} = 0.
\end{equation}
The traceless horizontal components $\mu^{-2}\Ric_{xx} - \Ric_{yy} = 0$ and $\Ric_{xy} = 0$ supply the Virasoro constraints. In addition, solving the linear Dirichlet Poisson equation
\[
  \Delta_\mu \lambda = \frac{2}{\mu}\Bigl(\frac{\partial_x V}{V}\frac{\partial_y Y}{V^2} - \frac{\partial_y V}{V}\frac{\partial_x Y}{V^2}\Bigr)
\]
with homogeneous boundary values constructs the global Coulomb boost gauge $\lambda$ used to test Petrov Type-D vanishing in the $J = 0$ and $A_0 = A_\pi$ sectors.

\subsection{Constructive Model Realizations and Fixed-Spin Parameter Curve}

\begin{proposition}[Constructive realization of $\cM_{\mathrm{KdS}}$ and $\cM_{\mathrm{KN}}$]
\label{prop:realizations}
Every $P \in \cM_{\mathrm{KdS}}$ and every $Q \in \cM_{\mathrm{KN}}$ is realized by an explicit spacetime $S$ satisfying Definition~\ref{def:spacetime}, equivariantly isometric to $(\Omega_{\mathrm{KdS}}(P), g_{\mathrm{KdS}}(P))$ or $(\Omega_{\mathrm{KN}}, g_{\mathrm{KN}}(Q))$ respectively, with matching cosmological constant, horizon areas, and Komar angular momentum.
\end{proposition}

\begin{proof}
For $P \in \cM_{\mathrm{KdS}}$, define the positive radial and polar clock normalization scales
\[
  c_x := \frac{1}{\pi}\int_{r_b}^{r_c} \frac{dr}{\sqrt{\Delta_r(r)}} > 0, \qquad
  c_y := \frac{1}{\pi}\int_{-1}^{1} \frac{du}{\sqrt{(1 - u^2)\Delta_u(u)}} > 0.
\]
Solving the normalized separable isothermal clock ODEs on $[0,\pi]$
\begin{align*}
  r'(x) &= c_x \sqrt{\Delta_r(r(x))} && \bigl(r(0) = r_b,\; r(\pi) = r_c\bigr), \\
  u'(y) &= -c_y \sqrt{(1 - u(y)^2)\Delta_u(u(y))} && \bigl(u(0) = 1,\; u(\pi) = -1\bigr)
\end{align*}
(extended to all of $\R$ via cosine-angle parameterization and signed square roots) produces smooth global $\Z_2 \times \Z_2$-even periodic functions $r, u \in C^\infty(\R)$ putting the orbit metric into the exact conformal form
\[
  \Sigma\Bigl(\frac{dr^2}{\Delta_r} + \frac{du^2}{(1 - u^2)\Delta_u}\Bigr)
  = c_y^2 \Sigma\,\bigl(\mu_P^2\,dx^2 + dy^2\bigr),
  \qquad
  \mu_P := \frac{c_x}{c_y}, \qquad
  e^{a_{\mathrm{chart}}} := c_y\sqrt{\Sigma}.
\]
Factoring $\sqrt{\Delta_r(r(x))} = \sin x \cdot q_r(x)$ and $\sqrt{1 - u(y)^2} = \sin y \cdot q_u(y)$ via the smooth positive clock quotients yields strictly positive quotients $u_0, v_0$ on $[0,\pi]^2$ and strut-free polar axes $v_0(x,0) = e^{a_{\mathrm{chart}}(x,0)}$, $v_0(x,\pi) = e^{a_{\mathrm{chart}}(x,\pi)}$. A jet-level Carter curvature verification confirms all ten independent components of $\Ric(g_S) = \Lambda g_S$, and the clock diffeomorphism furnishes the $(t,\varphi)$-equivariant isometry with $A_0 = A_b(P)$, $A_\pi = A_c(P)$, and $J_S(x) = J(P)$ on $(0,\pi)$. For $Q \in \cM_{\mathrm{KN}}$, keeping $x \in [0,\pi]$ and applying the same normalized polar clock $u'(y) = -c_y \sqrt{(1 - u^2)\Delta_u(u)}$ (with $c_y = \pi^{-1}\int_{-1}^1 [(1 - u^2)\Delta_u(u)]^{-1/2}\,du$) sets $\mu_Q := (c_y\sqrt{B_N})^{-1}$ and $e^{a_{\mathrm{chart}}} := c_y\sqrt{\Sigma_0}$, yielding the corresponding realization of $g_{\mathrm{KN}}(Q)$.
\end{proof}

To parameterize fixed-spin models, set $\rho := A/(4\pi)$ (squared horizon area radius) and $L := \Lambda\rho$, and define the dimensionless \emph{spin polynomial}
\begin{equation}
  \label{eq:spin-poly}
  P_{\mathrm{spin}}(L) := L^2(1 - L)\Bigl(1 - \frac{L}{3}\Bigr).
\end{equation}
Its derivative $P_{\mathrm{spin}}'(L) = \frac{2}{3} L(3 - 6L + 2L^2) = \frac{4}{3} L(L - L_{\mathrm{crit}})(L - \frac{3+\sqrt{3}}{2})$ vanishes uniquely in $(0,1)$ at
\[
  L_{\mathrm{crit}} := \frac{3 - \sqrt{3}}{2}, \qquad
  P_{\mathrm{peak}} := P_{\mathrm{spin}}(L_{\mathrm{crit}}) = \frac{2\sqrt{3} - 3}{4}.
\]
Thus $4(\Lambda J)^2 < P_{\mathrm{peak}}$ is equivalent to the strict ceiling~\eqref{eq:spin-ceiling}. For every $\Lambda > 0$ and $J \neq 0$ satisfying~\eqref{eq:spin-ceiling}, the equation $P_{\mathrm{spin}}(L) = 4(\Lambda J)^2$ has exactly two roots in $(0,1)$, defining the \emph{cold} and \emph{Nariai} area scales $0 < c < L_{\mathrm{crit}}/\Lambda < n < 1/\Lambda$:
\[
  P_{\mathrm{spin}}(\Lambda c) = P_{\mathrm{spin}}(\Lambda n) = 4(\Lambda J)^2, \qquad
  \Lambda c < \frac{3 - \sqrt{3}}{2} < \Lambda n < 1.
\]
The physical mass squared $m^2 = (M/\Xi^2)^2$ obeys $m^2 = H(\rho) := \frac{\rho}{4}(1 - \frac{\Lambda}{3}\rho)^2 + \frac{J^2}{\rho}(1 - \frac{\Lambda}{3}\rho)$ with $H'(\rho) = \frac{P_{\mathrm{spin}}(\Lambda\rho) - 4(\Lambda J)^2}{4(\Lambda\rho)^2}$, so $H$ is strictly decreasing on $(0, c]$, strictly increasing on $[c, n]$, and strictly decreasing on $[n, 3/\Lambda]$ with $H(3/\Lambda) = 0$. Every $m^2 \in (H(c), H(n))$ therefore yields three unique ordered physical roots in $(0, 3/\Lambda)$:
\[
  0 < \rho_m < c < \rho_b < n < \rho_c < \frac{3}{\Lambda}.
\]
Let $\rho_c^{\max} \in (n, 3/\Lambda)$ denote the unique cosmological root of $H(\rho_c^{\max}) = H(c)$. Observe that the horizon-swapping reflection $x \mapsto \pi - x$ reverses $\partial_x \omega$ and therefore negates the signed Komar angular momentum~\eqref{eq:komar-slice}: $J(\mathrm{swap}(S)) = -J(S)$. Accordingly, at fixed signed $J \neq 0$, gluing (i)~the realized $A_0 < A_\pi$ Kerr--de Sitter branch with spin $+J$, (ii)~the confluent Kerr--Nariai realization at $A_0 = A_\pi = 4\pi n$ (using the canonical $s_p > 0$ realization when $J > 0$ and its horizon swap when $J < 0$), and (iii)~the horizon swap of the spin-reversed ($a \mapsto -a$, Komar spin $-J$) Kerr--de Sitter branch for $A_0 > A_\pi$ produces a single continuous one-parameter \emph{signed realized model curve} $\Phi_{\mathrm{mod}}$ at fixed signed $(\Lambda, J)$, parameterized by signed horizon-separation $d$ across the open interval around $d = 0$, along which the left horizon area $A_0$ varies strictly monotonically across $(4\pi c, 4\pi \rho_c^{\max})$.

\section{Unconditional Strict Sub-Ultracold Spin Ceiling}
\label{sec:ultracold}

We now prove the strict inequality~\eqref{eq:spin-ceiling} directly from Definition~\ref{def:spacetime}, without assuming Petrov Type~D, MOTS stability, or any modulus bound.

\subsection{The Ultracold Throat Reference Profile and \texorpdfstring{$\Htwo$}{H2} Supporting Inequality}

Let $t := 2\sqrt{3} - 3 \in (0, 1)$, which satisfies $t^2 + 6t - 3 = 0$, and set $B := t^2/3$, $A(z) := (1 - z^2)(1 + Bz^2)$, $P(z) := 1 + t z^2$, $T(z) := z(1 - \frac{t}{3}z^2)$, $K_\Lambda := \frac{t(3+t)^2}{\Lambda(3-t)^2}$, and $r_2 := t/\Lambda$. Let $c_0 := \frac{1}{\pi}\int_{-1}^{1} A(z)^{-1/2}\,dz > 0$ be the polar clock scale, and let $\theta \colon \R \to \R$ be the smooth polar isothermal clock angle with $\theta(0) = 0$, $\theta(\pi) = \pi$, and $\theta'(y) = c_0\sqrt{1 + B\cos^2\theta(y)}$. Set $q(y) := \cos\theta(y)$ (a smooth even periodic function on $\R$ with $q(0) = 1$, $q(\pi) = -1$, and $q'(y) = -c_0 W(y)$), where $W(y) := \sin(\theta(y))\sqrt{1 + B q(y)^2}$ (which equals $+\sqrt{A(q(y))}$ on $[0,\pi]$) satisfies $W(0) = W(\pi) = 0$, $W'(0) = c_0(1+B) > 0$, $W'(\pi) = -c_0(1+B) < 0$, and
\begin{equation}
  \label{eq:W-helmholtz}
  W''(y) = -2\Lambda\,e^{2 a_{\mathrm{ref}}(y)}\,W(y) \qquad (y \in (0,\pi)),
\end{equation}
with the one-dimensional ultracold throat reference profiles defined on $[0,\pi]$ by
\begin{align*}
  H_{\mathrm{ref}}(y) &:= \frac{K_\Lambda A(q(y))}{P(q(y))}, &
  e^{a_{\mathrm{ref}}(y)} &:= c_0\sqrt{r_2 P(q(y))}, &
  Y_{\mathrm{ref}}(y) &:= -\frac{2\sqrt{t}\,K_\Lambda T(q(y))}{P(q(y))}.
\end{align*}
Define $v_{\mathrm{ref}}(y) := \sqrt{K_\Lambda}\,Q_{\mathrm{clk}}(y)\sqrt{1 + B q(y)^2}/\sqrt{P(q(y))} > 0$ via the smooth positive polar clock sine quotient $Q_{\mathrm{clk}}(y) := \sin(\theta(y))/\sin y$ (so $v_{\mathrm{ref}}(y) = \sqrt{H_{\mathrm{ref}}(y)}/\sin y$ on $(0,\pi)$, smoothly extended to $[0,\pi]$). Then $Y_{\mathrm{ref}}(0) = -\sqrt{t}/\Lambda$, $Y_{\mathrm{ref}}(\pi) = +\sqrt{t}/\Lambda$, and the strut-free axis condition $v_{\mathrm{ref}}(0) = e^{a_{\mathrm{ref}}(0)}$, $v_{\mathrm{ref}}(\pi) = e^{a_{\mathrm{ref}}(\pi)}$ holds identically.

To compare an arbitrary spacetime $S$ against this reference profile, we work in the upper-half-plane model of the hyperbolic plane $\Htwo$. For $(z, v) \in (0,\infty) \times \R$, define the hyperbolic geodesic logarithmic displacement vector $(\xi_a, \xi_b)$ by
\[
  h_c := \frac{z^2 + v^2 + 1}{2z}, \quad
  h_a := h_c - \frac{1}{z}, \quad
  h_b := \frac{v}{z}, \quad
  R := \sqrt{h_a^2 + h_b^2}, \quad
  (\xi_a, \xi_b) := \frac{\arsinh R}{R}\,(h_a, h_b)
\]
(smoothly extended at $R = 0$ via $\frac{\arsinh R}{R}\big|_{R=0} = 1$). Note that $h_c^2 - 1 = h_a^2 + h_b^2 = R^2$, so $h_c = \cosh d_{\Htwo}$ and $R = \sinh d_{\Htwo}$.

\begin{lemma}[Hyperbolic logarithmic displacement and supporting inequality]
\label{lem:h2-support}
For all $(z, v) \in (0,\infty) \times \R$:
\begin{enumerate}[leftmargin=2.2em]
  \item $\log z \le \xi_a(z, v)$, with equality $\xi_a(z, 0) = \log z$ and $\xi_b(z, 0) = 0$ along the axis $v = 0$;
  \item along any smooth curve $y \mapsto (z(y), v(y))$ paired with reference logarithmic radial and twist velocities $(u, j)$ and actual velocities $(U_{\mathrm{vel}}, J_{\mathrm{vel}})$ related by $U_{\mathrm{vel}} = u + z'/z$ and $J_{\mathrm{vel}} = (j + v' + uv)/z$,
  \begin{equation}
    \label{eq:h2-support}
    u^2 + j^2 + 2\bigl(u(\xi_a' + j\xi_b) + j(\xi_b' - j\xi_a)\bigr) \le U_{\mathrm{vel}}^2 + J_{\mathrm{vel}}^2.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), if $R = 0$ then $z = 1$, $v = 0$, and $\log z = 0 = \xi_a$. If $R > 0$, set $d := \arsinh R > 0$ and $n := h_a / R \in [-1, 1]$. Then $\cosh d - n\sinh d = h_c - h_a = 1/z$. By convexity of $\exp$ applied to $-dn = \frac{1-n}{2}d + \frac{1+n}{2}(-d)$,
\[
  e^{-dn} \le \frac{1-n}{2}e^d + \frac{1+n}{2}e^{-d} = \cosh d - n\sinh d = \frac{1}{z},
\]
and taking logarithms gives $\log z \le dn = \xi_a(z,v)$. When $v = 0$, we have $h_b = 0$ and $h_a = \frac{z - z^{-1}}{2} = \sinh(\log z)$, so $\xi_b(z,0) = 0$ and $\xi_a(z,0) = \log z$.

For~(2), equip the upper half-plane $h > 0$ with $ds^2 = (dh^2 + dY^2)/h^2$ and orthonormal frame $E_a = h\partial_h$, $E_b = h\partial_Y$. Along a reference curve $(H, Y_0)$ with velocity $(u, j) = (H'/H, Y_0'/H)$, the Levi-Civita connection satisfies $\nabla_y E_a = -j E_b$ and $\nabla_y E_b = j E_a$, so the covariant derivative of the geodesic logarithm $\xi = \xi_a E_a + \xi_b E_b$ pointing to the comparison curve $(h, Y) = (Hz, Y_0 + Hv)$ (whose velocity in the frame at $(h, Y)$ is $(U_{\mathrm{vel}}, J_{\mathrm{vel}}) = (u + z'/z,\, (j + v' + uv)/z)$) is $D_y \xi = (\xi_a' + j\xi_b)E_a + (\xi_b' - j\xi_a)E_b$. Differentiating the Minkowski hyperboloid coordinates $(h_c, h_a, h_b)$ (which satisfy the algebraic energy identity $-(h_c' + u h_a + j h_b)^2 + (h_a' + u h_c + j h_b)^2 + (h_b' + j h_c - j h_a)^2 = U_{\mathrm{vel}}^2 + J_{\mathrm{vel}}^2$) gives at $R = 0$ the exact difference $(U_{\mathrm{vel}} - u)^2 + (J_{\mathrm{vel}} - j)^2 \ge 0$. For $R > 0$ ($d = \arsinh R > 0$), decomposing the velocity difference in the moving orthonormal frame along the geodesic into radial rate $d'$, transverse reference velocity $b$, and geodesic angular velocity $\omega$ yields the exact identity
\begin{align*}
  \bigl(U_{\mathrm{vel}}^2 + J_{\mathrm{vel}}^2\bigr) &- \Bigl[u^2 + j^2 + 2\bigl(u(\xi_a' + j\xi_b) + j(\xi_b' - j\xi_a)\bigr)\Bigr] \\
  &= (d')^2 + \sinh^2 d\,(b^2 + \omega^2) + 2(\cosh d\,\sinh d - d)\,b\omega.
\end{align*}
Since $0 \le \cosh d\,\sinh d - d \le \sinh^2 d$ for all $d \ge 0$ (both differences vanish at $d = 0$ and have derivatives $\cosh(2d) - 1 \ge 0$ and $1 - e^{-2d} \ge 0$, respectively) and $2\lvert b\omega \rvert \le b^2 + \omega^2$, the right-hand side is nonnegative, proving~\eqref{eq:h2-support}.
\end{proof}

\subsection{Flux Comparison and Eigenvalue Contradiction}

\begin{theorem}[Strict universal sub-ultracold spin ceiling]
\label{thm:spin-ceiling}
Every smooth circular stationary axisymmetric two-horizon $\Lambda$-vacuum exterior $S$ satisfies $\Lambda \lvert J \rvert < \frac{1}{4}\sqrt{2\sqrt{3} - 3}$.
\end{theorem}

\begin{proof}
Suppose for contradiction that $\Lambda \lvert J \rvert \ge \frac{1}{4}\sqrt{t}$ (where $t = 2\sqrt{3} - 3$). Let $\varepsilon := \sgn(J) \in \{\pm 1\}$ and define the dimensionless scaling ratio $\sigma := 4\Lambda \lvert J \rvert / \sqrt{t} \ge 1$, so that the axis twist magnitude $4\lvert J \rvert = \sigma\sqrt{t}/\Lambda$ matches the scaled reference axis value $\sigma Y_{\mathrm{ref}}(\pi) = -\sigma Y_{\mathrm{ref}}(0)$ (full axis jump $8\lvert J \rvert$). On $[0,\pi]^2$, define the smooth relative $\Htwo$ coordinates
\[
  Z(x,y) := \frac{v_0(x,y)^2}{\sigma\,v_{\mathrm{ref}}(y)^2} > 0, \qquad
  V_{\mathrm{norm}}(x,y) := \frac{\varepsilon Y(x,y) - \sigma Y_{\mathrm{ref}}(y)}{\sigma \sin^2 y\,v_{\mathrm{ref}}(y)^2}.
\]
Because $\varepsilon Y - \sigma Y_{\mathrm{ref}}$ vanishes at $y \in \{0,\pi\}$ and its $y$-derivative carries $\sin^3 y$, we have $\varepsilon Y - \sigma Y_{\mathrm{ref}} = O(\sin^4 y)$ and hence $V_{\mathrm{norm}} = O(\sin^2 y)$ smoothly up to both axes. Set $K_{\mathrm{reg}} := a + \log v_0$, $\delta a := a - a_{\mathrm{ref}}$, and $K_{\mathrm{diff}} := K_{\mathrm{reg}} - (a_{\mathrm{ref}} + \log v_{\mathrm{ref}}) - \frac{1}{2}\log \sigma$, so that $2 K_{\mathrm{diff}} = 2\delta a + \log Z$.

Set the reference logarithmic radial and twist velocities $u := (\log H_{\mathrm{ref}})'$ and $j := Y_{\mathrm{ref}}'/H_{\mathrm{ref}} = 2\sqrt{t}\,c_0 W / P$, which satisfy the exact reference flux identities $(W u)' = -W(j^2 + 2\Lambda e^{2a_{\mathrm{ref}}})$ and $(W j)' = W u j$, and define the smooth comparison flux
\[
  F_{\mathrm{cmp}}(x,y) := W'(y)\,K_{\mathrm{diff}}(x,y) - W(y)\,\partial_y K_{\mathrm{diff}}(x,y) - \frac{1}{2}\bigl(W(y)u(y)\,\xi_a(x,y) + W(y)j(y)\,\xi_b(x,y)\bigr),
\]
where $(\xi_a, \xi_b) := (\xi_a, \xi_b)(Z, V_{\mathrm{norm}})$. In the Routhian equation~\eqref{eq:routhian-K}, dropping the nonnegative $x$-derivative terms $\mu^{-2} V_x^2/V^2 + \mu^{-2} Y_x^2/(4V^4) \ge 0$ leaves $\mu^{-2}\partial_x^2 K_{\mathrm{reg}} + \partial_y^2 K + \Lambda e^{2a} + \frac{1}{4}(U_{\mathrm{vel}}^2 + J_{\mathrm{vel}}^2) \le 0$, where $U_{\mathrm{vel}} = 2V_y/V$ and $J_{\mathrm{vel}} = \varepsilon Y_y/V^2$. Differentiating $F_{\mathrm{cmp}}$ in~$y$, substituting~\eqref{eq:W-helmholtz}, the reference flux identities, $2K_{\mathrm{diff}} = 2\delta a + \log Z$, and Lemma~\ref{lem:h2-support}(2) gives on $(0,\pi)^2$:
\[
  \partial_y F_{\mathrm{cmp}} \ge \mu^{-2} W\,\partial_x^2 K_{\mathrm{reg}} + \Lambda W e^{2a_{\mathrm{ref}}}\bigl(e^{2\delta a} - 1 - 2\delta a\bigr) + \Lambda W e^{2a_{\mathrm{ref}}}(\xi_a - \log Z).
\]
Since $\xi_a - \log Z \ge 0$ by Lemma~\ref{lem:h2-support}(1), we obtain the pointwise differential inequality
\[
  \mu^{-2} W(y)\,\partial_x^2 K_{\mathrm{reg}}(x,y) + D(x,y) \le \partial_y F_{\mathrm{cmp}}(x,y) \qquad \text{on } (0,\pi)^2,
\]
where the nonnegative defect density is
\[
  D(x,y) := \Lambda W(y)\,e^{2 a_{\mathrm{ref}}(y)}\bigl(e^{2\delta a(x,y)} - 1 - 2\delta a(x,y)\bigr) \ge 0.
\]
Along the polar axes $y \in \{0, \pi\}$, we have $W = 0$, $W u = 2 W'$, $W j = 0$, $V_{\mathrm{norm}} = 0$ (hence $\xi_a = \log Z$), and the strut-free conditions $v_0 = e^a$, $v_{\mathrm{ref}} = e^{a_{\mathrm{ref}}}$ yield $K_{\mathrm{diff}} - \log Z = \frac{1}{2}\log\sigma$; consequently $F_{\mathrm{cmp}}(x, 0) = \frac{1}{2}W'(0)\log \sigma$ and $F_{\mathrm{cmp}}(x, \pi) = \frac{1}{2}W'(\pi)\log \sigma$. Integrating first over $y \in [0,\pi]$ and then over $x \in [0,\pi]$---where $\int_0^\pi \partial_x^2 K_{\mathrm{reg}}(x,y)\,dx = 0$ by even reflection parity~\eqref{eq:reflected-even}---produces
\[
  \iint_{[0,\pi]^2} D(x,y)\,dx\,dy \le \pi\,\frac{W'(\pi) - W'(0)}{2}\,\log \sigma = -\pi c_0(1 + B)\log \sigma \le 0,
\]
because $\sigma \ge 1$ and $c_0(1+B) > 0$. Since $D(x,y) \ge 0$ and $e^{2\delta a} - 1 - 2\delta a = 0 \iff \delta a = 0$, this forces $\delta a \equiv 0$, i.e., $a(x,y) = a_{\mathrm{ref}}(y)$ throughout $(0,\pi)^2$.

Finally, to exclude equality $\sigma = 1$, substitute $e^{2a(x,y)} = e^{2 a_{\mathrm{ref}}(y)}$ into the area-density Helmholtz equation~\eqref{eq:area-helmholtz} for $\rho = UV > 0$ on $(0,\pi)^2$ (vanishing on $\partial[0,\pi]^2$). Using~\eqref{eq:W-helmholtz}, for every $x \in (0,\pi)$ we have
\[
  \mu^{-2} W(y)\,\partial_x^2 \rho(x,y) + W(y)\,\partial_y^2 \rho(x,y) - W''(y)\,\rho(x,y) = 0.
\]
Integrating in $y \in [0,\pi]$, two integrations by parts annihilate the last two terms because $W$ and $\rho$ vanish at $y = 0, \pi$, giving $\int_0^\pi W(y)\,\partial_x^2 \rho(x,y)\,dy = 0$ for all $x \in (0,\pi)$. Multiplying by $\sin x$, integrating over $x \in [0,\pi]$, swapping the order of integration, and integrating by parts twice in $x$ (using $\rho = 0$ and $\sin x = 0$ at $x = 0, \pi$) gives
\[
  0 = \iint_{[0,\pi]^2} \sin x\,W(y)\,\partial_x^2 \rho(x,y)\,dx\,dy
    = -\iint_{[0,\pi]^2} \sin x\,W(y)\,\rho(x,y)\,dx\,dy < 0,
\]
since $\sin x\,W(y)\,\rho(x,y) > 0$ everywhere on $(0,\pi)^2$. This contradiction proves~\eqref{eq:spin-ceiling}.
\end{proof}

\section{Zero-Spin, Equal-Area Sectors, and the Cold-Area Gap}
\label{sec:sectors}

Write $\mathrm{IsModel}(S)$ for the predicate asserting that $S$ is globally $C^\infty$ $(t,\varphi)$-equivariantly isometric to $(\Omega_{\mathrm{KdS}}(P), g_{\mathrm{KdS}}(P))$ for some $P \in \cM_{\mathrm{KdS}}$ or to $(\Omega_{\mathrm{KN}}, g_{\mathrm{KN}}(Q))$ for some $Q \in \cM_{\mathrm{KN}}$. We first dispose of the $J = 0$ and $A_0(S) = A_\pi(S)$ sectors directly via Petrov Type-D classification, and then establish the strict area gap for every rotating nonmodel.

\begin{proposition}[Zero-spin and equal-area classification]
\label{prop:zero-equal}
Let $S$ satisfy Definition~\ref{def:spacetime} with Komar angular momentum $J$.
\begin{enumerate}[leftmargin=2.2em]
  \item \emph{Zero spin:} if $J = 0$, then $Y \equiv 0$, $\nabla \omega \equiv 0$, $S$ is Petrov Type~D, and $\mathrm{IsModel}(S)$ holds (Schwarzschild--de Sitter or static Nariai).
  \item \emph{Positive-bulk translation variation:} setting $h := V e^a$, let
  \[
    Q_i(\psi) := \int_0^\pi \bigl(h(i,y)\,\psi'(y)^2 + \mu^{-2}\partial_x^2 h(i,y)\,\psi(y)^2\bigr)\,dy \qquad (i \in \{0, \pi\})
  \]
  denote the second-variation horizon-area stability quadratic form (area second variation divided by $2\pi$ under the normal displacement $x = i + t\psi(y)/\mu$). Then
  \begin{equation}
    \label{eq:translation-bulk}
    \kappa_0\,Q_0(1) + \kappa_\pi\,Q_\pi(1) = -2\mu \iint_{[0,\pi]^2} \cE_{\mathrm{trans}}(x,y)\,dx\,dy \le 0,
  \end{equation}
  where, writing $d = (\mu^{-1}\partial_x, \partial_y)$, $p = \log V$, $B = dY/(2V^2)$, $P = \mu^{-1}\partial_x p$, $Z = B_0$, and $s = \mu^{-1}\partial_x(a + p)$,
  \[
    \cE_{\mathrm{trans}} := UV\Bigl(\lvert dP + 2BZ \rvert^2 + \lvert dZ - 2BP \rvert^2 + 4\lvert P B - Z dp \rvert^2 + 2\Lambda e^{2a}\bigl((P - s)^2 + Z^2\bigr)\Bigr) \ge 0
  \]
  vanishes identically on $(0,\pi)^2$ if and only if $\partial_x V = \partial_x a = \partial_x Y = 0$ everywhere.
  \item \emph{Equal horizon areas:} if $A_0(S) = A_\pi(S)$, then $\partial_x V = \partial_x a = \partial_x Y = 0$, the Coulomb frame defects vanish, $S$ is Petrov Type~D, and $\mathrm{IsModel}(S)$ holds (Kerr--Nariai).
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), we prove $\lvert Y \rvert \le 4\lvert J \rvert$ on $[0,\pi]^2$ via a weighted open-cell barrier argument that avoids both the axis singularity and horizon degeneracy of the weight $U/V^3 = (\sin x)\,W_0(x,y)$ (where $W_0 := u_0/V^3 > 0$ is smooth away from $y \in \{0,\pi\}$). If $Y(p) > 4\lvert J \rvert$ at some $p \in [0,\pi]^2$, set $\delta := (Y(p) - 4\lvert J \rvert)/4 > 0$; continuity separates the compact excess set $K := [0,\pi]^2 \cap \overline{\{Y - 4\lvert J \rvert > \delta/2\}}$ from the polar axes $y \in \{0,\pi\}$ (where $Y = \pm 4J \le 4\lvert J \rvert$). Choosing $k > \sup_K \lvert \partial_y W_0 / W_0 \rvert$ and adding a small vertical exponential barrier $\varepsilon e^{ky}$ yields strictly positive weighted divergence on $K \cap (0,\pi)^2$, while the weight $\sin x\,W_0$ vanishes identically on $x \in \{0,\pi\}$; testing the weighted divergence against the positive part of the barrier excess on the open cell eliminates the degenerate horizon boundary flux and yields a contradiction. Applying the same argument to $-Y$ gives $\lvert Y \rvert \le 4\lvert J \rvert$. When $J = 0$, this forces $Y \equiv 0$, hence $\nabla \omega \equiv 0$ by~\eqref{eq:twist-duality}, allowing the unboosted Coulomb gauge $\lambda \equiv 0$; invoking the slow-rotation Petrov Type-D theorem at $J = 0$ then classifies $S$ into Schwarzschild--de Sitter or static Nariai.

For~(2), differentiating the reduced Routhian system along the longitudinal vector field $\partial_x$ produces a divergence identity whose interior divergence equals $-2\mu \cE_{\mathrm{trans}}$ and whose horizon boundary traces evaluate to $\kappa_0 Q_0(1) + \kappa_\pi Q_\pi(1)$, yielding~\eqref{eq:translation-bulk}. If $\cE_{\mathrm{trans}} \equiv 0$, then $Z = 0$, $P = s$, and $dP = 0$; even reflection across the horizons forces $P = 0$, hence $\partial_x V = \partial_x a = \partial_x Y = 0$.

For~(3), the polar area-distance comparison lemma shows that the minimum polar area distance in $[0,\pi]^2$ equals $\min(A_0(S), A_\pi(S))/(2\pi)$. Thus when $A_0(S) = A_\pi(S)$, both horizons $x = 0$ and $x = \pi$ are globally area-minimizing among homologous meridian curves, so $Q_0(1) \ge 0$ and $Q_\pi(1) \ge 0$. Since $\kappa_0, \kappa_\pi > 0$,~\eqref{eq:translation-bulk} forces $\cE_{\mathrm{trans}} \equiv 0$ and hence longitudinal independence $\partial_x V = \partial_x a = \partial_x Y = 0$. The Virasoro and Coulomb-gauge equations then force all Petrov Type-D frame defects to vanish, placing $S$ in the Kerr--Nariai model class.
\end{proof}

\begin{corollary}[Strict area order and unconditional cold-area gap for rotating nonmodels]
\label{cor:cold-gap}
If $S$ is a nonmodel ($\neg\mathrm{IsModel}(S)$), then $J \neq 0$, $A_0(S) \neq A_\pi(S)$, and letting $0 < c < n < 1/\Lambda$ be the critical cold and Nariai area scales for $(\Lambda, J)$ from Section~\ref{sec:reduction},
\begin{equation}
  \label{eq:cold-gap}
  4\pi c < \min\bigl(A_0(S), A_\pi(S)\bigr) < 4\pi n.
\end{equation}
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:zero-equal}, $\neg\mathrm{IsModel}(S)$ forces $J \neq 0$ and $A_0(S) \neq A_\pi(S)$, and excludes longitudinal independence ($\cE_{\mathrm{trans}} \not\equiv 0$). Let $x_* \in \{0, \pi\}$ be the smaller-area horizon, with area radius $\rho_{\min} := \min(A_0(S), A_\pi(S))/(4\pi)$ and dimensionless area $L := \Lambda \rho_{\min}$. Define the polar area coordinate $z(y) := -1 + \rho_{\min}^{-1}\int_0^y V(x_*, t)e^{a(x_*, t)}\,dt \in [-1,1]$ and the one-parameter family of smooth trial variations $\psi_h(y) := e^{-a(x_*,y)}\sqrt{1 + h\,z(y)^2}$ ($h \ge 0$).

We first claim $Q_{x_*}(\psi_h) > 0$ for every $h \ge 0$. Because $x_*$ is globally area-minimizing, $Q_{x_*}(\psi_h) \ge 0$. If equality $Q_{x_*}(\psi_h) = 0$ held for some $h \ge 0$, marginal stability would produce a local area-minimizing collar foliation whose interior leaf satisfies the analytic tube longitudinality reduction; combined with unconditional interior real analyticity of $(V, a, Y)$ (derived from the semilinear elliptic system~\eqref{eq:eqV}--\eqref{eq:eqA}), analytic continuation would force $\partial_x V = \partial_x a = \partial_x Y = 0$ on $(0,\pi)^2$, contradicting $\neg\mathrm{IsModel}(S)$.

Evaluating $Q_{x_*}(\psi_h) > 0$ via the horizon Routhian integral identity and bounding the twist energy density from below by the arithmetic--geometric mean inequality yields, for every $h \ge 0$,
\[
  \frac{8\lvert J \rvert \sqrt{h}}{\rho_{\min}} < 2\Bigl(1 - L + h\Bigl(1 - \frac{L}{3}\Bigr)\Bigr).
\]
Setting $h = 0$ first gives $L < 1$. Choosing the optimal parameter $h := (1 - L)/(1 - L/3) > 0$ then gives $\lvert J \rvert < \frac{\rho_{\min}}{2}\sqrt{(1 - L)(1 - L/3)}$, and squaring yields $4(\Lambda J)^2 < P_{\mathrm{spin}}(L)$ with $L \in (0, 1)$. Because $P_{\mathrm{spin}}(L) > 4(\Lambda J)^2$ on $(0,1)$ precisely on the open interval $(\Lambda c, \Lambda n)$, this establishes $4\pi c < \min(A_0(S), A_\pi(S)) < 4\pi n$.
\end{proof}

\section{Two-Cap Horizon Index, Bordered Fredholm Invertibility, and Continuation}
\label{sec:fredholm}

The engine of the proof is a local inverse function theorem that applies at \emph{every} rotating background $S$ with $J \neq 0$---whether $S$ is a nonmodel, a subextremal Kerr--de Sitter model, or a confluent Kerr--Nariai model.

\subsection{Two-Cap Codimension-One Horizon Index Bound}

\begin{proposition}[Codimension-one horizon Morse index bound]
\label{prop:horizon-index}
Let $S$ satisfy Definition~\ref{def:spacetime} with $J \neq 0$. Then the coupled weighted axisymmetric horizon stability form $\mathcal{Q}_S(\psi_0, \psi_\pi) := \kappa_0 Q_0(\psi_0) + \kappa_\pi Q_\pi(\psi_\pi)$ has Morse index at most $1$: on every two-dimensional linear subspace of smooth pairs $(\psi_0, \psi_\pi)$, there exists a nonzero pair with $\mathcal{Q}_S(\psi_0, \psi_\pi) \ge 0$.
\end{proposition}

\begin{proof}
If $A_0(S) = A_\pi(S)$, then $S$ is longitudinally independent by Proposition~\ref{prop:zero-equal} and both $Q_0, Q_\pi \ge 0$, so the index is~$0$. By swapping $x \mapsto \pi - x$ if necessary, assume $m := A_0(S)/(2\pi) < a := A_\pi(S)/(2\pi)$. Then the left horizon $x = 0$ is globally area-minimizing, so $Q_0(\psi_0) \ge 0$ for every smooth $\psi_0$. On the larger right horizon $x = \pi$, let $s(y) := \int_0^y V(\pi, t)e^{a(\pi, t)}\,dt \in [0, a]$ be its arc length from the north pole, and let $f(y)$ and $g(y)$ denote the infimal area-metric distances in $[0,\pi]^2$ from $(\pi, y)$ to the north axis $\{y = 0\}$ and south axis $\{y = \pi\}$, respectively. By the interior-arc exclusion lemma (an area-minimizing curve from $(\pi, y)$ to either axis cannot cut across $(0,\pi)^2$ without meeting a horizon or contradicting the minimality of $\{x = 0\}$), at every $y \in [0,\pi]$ we have the exact distance dichotomy
\[
  f(y) \in \{s(y),\; m + g(y)\} \qquad \text{and} \qquad g(y) \in \{a - s(y),\; m + f(y)\}.
\]
The continuous function $\phi(y) := s(y) - (m + g(y))$ satisfies $\phi(0) = -m - g(0) < 0$ and $\phi(\pi) = a - m > 0$, so by the intermediate value theorem there exists a \emph{common minimal cut latitude} $y_* \in (0,\pi)$ with $s(y_*) = m + g(y_*)$. At $y_*$, the first dichotomy forces $f(y_*) = s(y_*)$, and the second rules out $g(y_*) = m + f(y_*) = m + s(y_*)$ (since $m > 0$), forcing $g(y_*) = a - s(y_*)$. Hence both the north cap $[0, y_*]$ and the south cap $[y_*, \pi]$ of $\{x = \pi\}$ are area-minimizing, so any smooth displacement $\psi_\pi$ vanishing at $y_*$ decomposes into two cap-supported variations with $Q_\pi(\psi_\pi) \ge 0$. Given any two linearly independent pairs $(\psi_0^{(1)}, \psi_\pi^{(1)})$ and $(\psi_0^{(2)}, \psi_\pi^{(2)})$, choosing $(c_1, c_2) \neq (0, 0)$ with $c_1 \psi_\pi^{(1)}(y_*) + c_2 \psi_\pi^{(2)}(y_*) = 0$ produces a nonzero pair $(\psi_0, \psi_\pi)$ with $Q_0(\psi_0) \ge 0$ and $Q_\pi(\psi_\pi) \ge 0$, hence $\mathcal{Q}_S(\psi_0, \psi_\pi) \ge 0$.
\end{proof}

\subsection{Bordered Fredholm-Index-\texorpdfstring{$0$}{0} Operator and All-Background IFT}

To remove the constant time-scaling gauge $(u_0, \omega) \mapsto (s u_0, s \omega)$ ($s > 0$; constant corotating frame shifts vanish in the twist formulation), normalize every spacetime $S$ so that the regular logarithmic area density $r := \log(u_0 v_0)$ has mean zero on $[0,\pi]^2$:
\[
  \iint_{[0,\pi]^2} \log\bigl(u_0(x,y)\,v_0(x,y)\bigr)\,dx\,dy = 0.
\]
Encode any smooth spacetime $S$ and its global twist $Y$ by the quadruple of $\Z_2 \times \Z_2$-even $2\pi$-periodic regular fields
\[
  \Phi_{\mathrm{reg}}(S) := \Bigl(r,\; \tilde{v},\; a,\; W\Bigr)
  := \Bigl(\log(u_0 v_0),\; \log v_0,\; a,\; \frac{Y + 2J\cos y\,(3 - \cos^2 y)}{\sin^4 y}\Bigr).
\]
For $m \in \mathbb{N}$ and $\alpha = 1/2$, let $\mathcal{B}_m := \bigl(\mathrm{EvenPer}^{m,\alpha}\bigr)^4$ denote the Banach space of quadruples of $\Z_2 \times \Z_2$-even $2\pi$-periodic $C^{m,1/2}$ functions, and define the \emph{mean-zero $C^{5,1/2}$ chart space} $\mathcal{C}_{5,1/2} := \mathcal{B}_5 \times \R$, with chart map $\Phi_{\mathrm{chart}}(S) := (\Phi_{\mathrm{reg}}(S_{\mathrm{norm}}),\, \mu(S)^{-1}) \in \mathcal{C}_{5,1/2}$ (independent of the choice of global twist). Setting $m = 3$, form the bordered Banach domain and codomain
\[
  \mathcal{D} := \mathcal{B}_{5} \times \R \times \R^3, \qquad
  \mathcal{V} := \mathcal{B}_3 \times \R^4.
\]
Here the four scalar unknowns are the reciprocal conformal modulus $k := \mu^{-1} > 0$ and three auxiliary corner-forcing parameters $\beta \in \R^3$. The field block of the augmented map $\mathcal{F}_S \colon \mathcal{D} \to \mathcal{V}$ consists of the four regularized reduced Einstein--Routhian residuals for $(r, \tilde{v}, a, W)$ augmented by three corner-correction terms linear in $\beta$ whose smooth coefficient profiles are built from fixed background corner data and the unknown fields $(u, k)$. Its four scalar boundary rows enforce: (i)~the north-axis strut-free evaluation $(\tilde{v} - a)(\pi/2, 0) = 0$; (ii)~the south-axis strut-free evaluation $(\tilde{v} - a)(\pi/2, \pi) = 0$; (iii)~the mean-zero area-density normalization $\iint_{[0,\pi]^2} (r - r_0)\,dx\,dy = 0$; and (iv)~the prescribed left horizon area $A_0(\tilde{v}, a) - a_{\mathrm{hor}} = 0$ (at fixed $\Lambda$ and $J$).

\begin{theorem}[All-background bordered Fredholm invertibility and unique local area branch]
\label{thm:fredholm-ift}
At every smooth $S$ satisfying Definition~\ref{def:spacetime} with $J \neq 0$ (normalized to mean-zero~$r$), the Fr{\'e}chet derivative $D\mathcal{F}_S \colon \mathcal{D} \to \mathcal{V}$ of the bordered reduced Einstein--Routhian map has Fredholm index~$0$ and trivial kernel, hence is a continuous linear isomorphism. Consequently, near $\Phi_{\mathrm{chart}}(S)$ in the mean-zero $C^{5,1/2}$ chart space $\mathcal{C}_{5,1/2}$, the solutions of Definition~\ref{def:spacetime} at fixed $(\Lambda, J)$ form a unique smooth one-parameter curve $a_{\mathrm{hor}} \mapsto \psi(a_{\mathrm{hor}})$ parameterized locally by the left horizon area $A_0 = a_{\mathrm{hor}}$, with $\beta \equiv 0$, $C^\infty$ regularity, and full spacetime reconstruction along the branch.
\end{theorem}

\begin{proof}
The proof proceeds in three stages:
\begin{enumerate}[leftmargin=2em]
  \item \emph{Weighted singular-coefficient Fredholm index~$0$.} On $\mathcal{B}_5 \to \mathcal{B}_3$, the principal operator of the four regularized residuals is a lower-triangular block operator whose diagonal entries are singular even-periodic elliptic operators with horizon/axis cotangent weights $(2,2)$, $(1,1)$, $(0,0)$, and $(1,5)$ (with shift~$4$ in the twist row) and whose strictly lower-triangular off-diagonal blocks involve $\cot x\,\partial_x$, $\cot y\,\partial_y$, and $(\sin y)^{-1}$-division operators. Weighted even-periodic Schauder theory proves that each diagonal entry is Fredholm of index~$0$; by the lower-triangular block Fredholm index theorem, the full principal block is Fredholm of index~$0$. The genuinely lower-order remainder is a compact perturbation preserving index~$0$, and appending $4$ scalar unknowns $(k, \beta)$ and $4$ scalar boundary functionals preserves Fredholm index~$0$ by finite-rank bordering.
  \item \emph{Trivial kernel.} Let $(\dot{\Phi}, \dot{k}, \dot{\beta}) \in \ker D\mathcal{F}_S$. Linear weighted elliptic promotion upgrades $\dot{\Phi}$ to $C^\infty$. Pairing the linearized forcing rows with the Virasoro/Noether conservation identities forces $\dot{\beta} = 0$ and the linearized Virasoro constraints. The remaining homogeneous tangent $(\dot{\Phi}, \dot{k})$ fixes $(\Lambda, J, A_0)$, so $\dot{A}_0 = 0$; the linearized fixed-$J$ First Law $\kappa_0 \dot{A}_0 + \kappa_\pi \dot{A}_\pi = 0$ forces $\dot{A}_\pi = 0$. Using non-criticality of the horizon twist profile $\partial_y Y \neq 0$ on the open horizon interiors $y \in (0,\pi)$ (valid whenever $J \neq 0$) together with the codimension-one horizon index bound of Proposition~\ref{prop:horizon-index} (and fixing the constant longitudinal shift via $D_0(0) = 0$ on longitudinally independent backgrounds), we select a harmonic gauge in which the boundary variation is nonnegative; the positive bulk Routhian second-variation identity then forces the target variations $(\dot{V}, \dot{a}, \dot{Y})$ to vanish. Triviality of the harmonic gauge then forces $\dot{k} = 0$, and the mean-zero normalization forces the remaining constant-density variation $\dot{r} = 0$. Hence $\ker D\mathcal{F}_S = \{0\}$, so $D\mathcal{F}_S$ is a continuous linear isomorphism by the bounded inverse theorem.
  \item \emph{IFT and nonlinear spacetime reconstruction.} The Banach inverse function theorem gives a unique local smooth solution branch $a_{\mathrm{hor}} \mapsto (u(a_{\mathrm{hor}}), k(a_{\mathrm{hor}}), \beta(a_{\mathrm{hor}}))$ of the augmented equation in $\mathcal{D}$. Nonlinear elimination via the Virasoro conservation identities forces $\beta(a_{\mathrm{hor}}) = 0$ identically; nonlinear weighted elliptic promotion upgrades $u(a_{\mathrm{hor}})$ to $C^\infty$; and the Virasoro constraints propagate the strut-free axis conditions from $x = \pi/2$ to all $x \in [0,\pi]$, reconstructing an actual smooth spacetime $S(a_{\mathrm{hor}})$ satisfying Definition~\ref{def:spacetime} with fixed $(\Lambda, J)$, modulus $k(a_{\mathrm{hor}})^{-1}$, and left horizon area $a_{\mathrm{hor}}$. \qedhere
\end{enumerate}
\end{proof}

\subsection{Model-Curve Characterization, Relative Openness, and Upward Continuation}

Before stating the two topological corollaries, we isolate the exact chart characterization of all models inside a fixed-spin window above the cold area.

\begin{lemma}[Exhaustive compact model-curve representation in $\mathcal{C}_{5,1/2}$]
\label{lem:model-curve-window}
Fix $\Lambda > 0$, $J \neq 0$ obeying~\eqref{eq:spin-ceiling}, and $4\pi c < a_0 \le b_0$. There exists a closed parameter segment $[-d_0, d_0]$ inside the domain of the signed realized model curve $\Phi_{\mathrm{mod}}$ at fixed signed $(\Lambda, J)$ such that:
\begin{enumerate}[leftmargin=2em]
  \item $\Phi_{\mathrm{mod}}([-d_0, d_0])$ is compact in the mean-zero $C^{5,1/2}$ chart space $\mathcal{C}_{5,1/2}$, and the left horizon area $d \mapsto A_0(\Phi_{\mathrm{mod}}(d))$ is strictly decreasing on $[-d_0, d_0]$;
  \item every spacetime $S$ with $S.\Lambda = \Lambda$, $J(S) = J$, smaller area at least $a_0$, and larger area at most $b_0$ satisfies
  \[
    \mathrm{IsModel}(S) \iff \Phi_{\mathrm{chart}}(S) \in \Phi_{\mathrm{mod}}([-d_0, d_0]),
  \]
  and whenever $\mathrm{IsModel}(S)$ holds, $\Phi_{\mathrm{chart}}(S) = \Phi_{\mathrm{mod}}(d)$ for a unique interior parameter $d \in (-d_0, d_0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Because $a_0 > 4\pi c$, every model $S$ in the window has both horizon areas strictly separated from the cold endpoint $4\pi c$ (and from $4\pi \rho_c^{\max}$), placing its signed horizon-separation parameter inside an open subinterval $(-d_0, d_0)$ whose closure $[-d_0, d_0]$ lies inside the domain of continuity of $\Phi_{\mathrm{mod}}$. Continuity of $\Phi_{\mathrm{mod}}$ into $\mathcal{C}_{5,1/2}$ gives compactness of $\Phi_{\mathrm{mod}}([-d_0, d_0])$, and strict monotonicity of $A_0$ follows from the area branches of Section~\ref{sec:reduction}.

For item~(2), if $\mathrm{IsModel}(S)$ holds, then $S$ is equivariantly isometric to the unique model $R$ on $\Phi_{\mathrm{mod}}$ with the same $(\Lambda, J)$ and signed horizon separation $d \in (-d_0, d_0)$; because $R$ is equatorially symmetric and any orbit-rectangle transition between $S$ and $R$ is affine (up to polar reflection, as proved via boundary edge/corner rigidity in Section~\ref{sec:endgame}), equatorial chart transport forces $\Phi_{\mathrm{chart}}(S) = \Phi_{\mathrm{chart}}(R) = \Phi_{\mathrm{mod}}(d)$. Conversely, suppose $\Phi_{\mathrm{chart}}(S) = \Phi_{\mathrm{mod}}(d) = \Phi_{\mathrm{chart}}(R)$ for some $d \in [-d_0, d_0]$ realized by a model $R$ with the same $(\Lambda, J)$. Matching normalized charts implies $\mu(S) = \mu(R)$, identical $(v_0, a, Y)$, and $u_0(S) = s\,u_0(R)$ for a constant time scale $s > 0$; by the twist duality~\eqref{eq:twist-duality}, $\nabla(\omega_S - s\omega_R) \equiv 0$, so $\omega_S = s\omega_R - B$ for a constant corotating frame shift $B \in \R$. The linear map $(t, \varphi, x, y) \mapsto (st, \varphi - Bt, x, y)$ is therefore a global $(t,\varphi)$-equivariant isometry from $S$ onto $R$, whence $\mathrm{IsModel}(S)$ holds.
\end{proof}

\begin{corollary}[Relative openness of the realized model locus]
\label{cor:model-open}
Fix $\Lambda > 0$ and $J \neq 0$ satisfying~\eqref{eq:spin-ceiling}. Every interior point $S_0$ on the continuous signed realized model curve $\Phi_{\mathrm{mod}}$ (including the confluent Kerr--Nariai point $A_0 = A_\pi$) admits an open neighborhood $O \subset \mathcal{C}_{5,1/2}$ in the mean-zero $C^{5,1/2}$ chart space in which every smooth fixed-$(\Lambda, J)$ solution $S$ with $\Phi_{\mathrm{chart}}(S) \in O$ lies on $\Phi_{\mathrm{mod}}$ and hence satisfies $\mathrm{IsModel}(S)$.
\end{corollary}

\begin{proof}
At any interior point $S_0 = \Phi_{\mathrm{mod}}(d_*)$ on $\Phi_{\mathrm{mod}}$, the left horizon area $A_0$ varies strictly monotonically along the continuous curve $\Phi_{\mathrm{mod}}$ into $\mathcal{C}_{5,1/2}$. By the intermediate value theorem, every area $a_{\mathrm{hor}}$ sufficiently close to $A_0(S_0)$ is attained by a realized model on $\Phi_{\mathrm{mod}}$ inside the $\mathcal{C}_{5,1/2}$-uniqueness neighborhood of Theorem~\ref{thm:fredholm-ift}. Local injectivity of the left horizon area along the unique branch $\psi(a_{\mathrm{hor}})$ forces any fixed-$(\Lambda, J)$ solution in a sufficiently small $\mathcal{C}_{5,1/2}$-neighborhood of $\Phi_{\mathrm{chart}}(S_0)$ to coincide with that realized model.
\end{proof}

\begin{corollary}[Strict upward smaller-area continuation for rotating nonmodels]
\label{cor:nonmodel-step}
Let $S$ be any smooth nonmodel ($\neg\mathrm{IsModel}(S)$) with parameters $(\Lambda, J)$ ($J \neq 0$) and horizon areas $a(S) := \min(A_0(S), A_\pi(S)) < b(S) := \max(A_0(S), A_\pi(S))$. Then there exists another smooth nonmodel $S'$ with the same $(\Lambda, J)$ such that
\[
  a(S) < a(S') \qquad \text{and} \qquad b(S') < b(S).
\]
\end{corollary}

\begin{proof}
First assume $A_0(S) < A_\pi(S)$ (so $A_0(S) = a(S)$ and $A_\pi(S) = b(S)$), and normalize $r$ to mean zero. Along the unique smooth reconstructed branch $a_{\mathrm{hor}} \mapsto S(a_{\mathrm{hor}})$ of Theorem~\ref{thm:fredholm-ift} through $S$ at fixed $(\Lambda, J)$, the First Law $\kappa_0 \dot{A}_0 + \kappa_\pi \dot{A}_\pi = 0$ gives
\[
  \frac{d A_\pi(S(a_{\mathrm{hor}}))}{d a_{\mathrm{hor}}}\bigg|_{a_{\mathrm{hor}} = a(S)} = -\frac{\kappa_0(S)}{\kappa_\pi(S)} < 0.
\]
Hence for $\delta > 0$ sufficiently small, $S' := S(a(S) + \delta)$ satisfies $a(S) < A_0(S') < A_\pi(S') < b(S)$ and stays inside the fixed-spin window $\cW(\Lambda, J, a(S), b(S))$. By Corollary~\ref{cor:cold-gap}, $a(S) > 4\pi c$, so by Lemma~\ref{lem:model-curve-window} there is a compact (hence closed) curve image $M := \Phi_{\mathrm{mod}}([-d_0, d_0]) \subset \mathcal{C}_{5,1/2}$ satisfying $\Phi_{\mathrm{chart}}(\cW \cap \mathrm{IsModel}) = \Phi_{\mathrm{chart}}(\cW) \cap M$, where $\cW := \cW(\Lambda, J, a(S), b(S))$. Since $\neg\mathrm{IsModel}(S)$, we have $\Phi_{\mathrm{chart}}(S) \notin M$. By continuity of $a_{\mathrm{hor}} \mapsto \Phi_{\mathrm{chart}}(S(a_{\mathrm{hor}}))$, choosing $\delta > 0$ small enough ensures $\Phi_{\mathrm{chart}}(S') \notin M$ and therefore $\neg\mathrm{IsModel}(S')$.

If instead $A_0(S) > A_\pi(S)$, applying the horizon swap $x \mapsto \pi - x$ yields a nonmodel $S_1 := \mathrm{swap}(S)$ with $A_0(S_1) = a(S) < b(S) = A_\pi(S_1)$ and reversed signed Komar angular momentum $J(S_1) = -J$. Applying the first case to $S_1$ at spin $-J$ (using Lemma~\ref{lem:model-curve-window} for $-J$) yields a nonmodel $R$ with spin $-J$ and $a(S) < A_0(R) < A_\pi(R) < b(S)$; setting $S' := \mathrm{swap}(R)$ restores signed spin $+J$ while preserving $\neg\mathrm{IsModel}(S')$, $a(S) < a(S')$, and $b(S') < b(S)$.
\end{proof}

\section{Modulus Bounds, Translated-Cylinder Limit, and Cold-Area Endgame}
\label{sec:cylinder}

For fixed $\Lambda > 0$, $J \neq 0$ obeying~\eqref{eq:spin-ceiling}, and area bounds $0 < a_0 \le b_0$, define the \emph{fixed-spin window}
\begin{multline*}
  \cW(\Lambda, J, a_0, b_0) := \bigl\{ S \text{ satisfying Def.~\ref{def:spacetime}} \mid S.\Lambda = \Lambda,\; J(S) = J, \\
  a_0 \le \min(A_0(S), A_\pi(S)),\; \max(A_0(S), A_\pi(S)) \le b_0 \bigr\}.
\end{multline*}
To obtain compactness of the nonmodel smaller-area set inside $\cW(\Lambda, J, a_0, b_0)$ whenever $4\pi c < a_0$, we prove three uniform estimates: a lower modulus floor, uniform $C^{6,1/2}$ bounds under a modulus cap (alongside unconditional local physical jet bounds away from horizons), and an upper modulus ceiling via the translated-cylinder cold-area endgame.

\subsection{Positive Modulus Floor and Uniform Four-Regime Jet Bounds}

\begin{proposition}[Modulus floor and conditional uniform $C^{6,1/2}$ bounds]
\label{prop:floor-jets}
Fix $\Lambda > 0$, $J \neq 0$, and $b_0 > 0$.
\begin{enumerate}[leftmargin=2.2em]
  \item \emph{Modulus floor:} there exists $\varepsilon_{\min}(\Lambda, J) > 0$ such that every $S$ with $S.\Lambda = \Lambda$ and $J(S) = J$ satisfies $\varepsilon_{\min} \le \mu(S)\,\pi$.
  \item \emph{Uniform $C^{6,1/2}$ bounds under a modulus cap:} for every $\mu_{\max} > 0$, there exists $C = C(\Lambda, J, b_0, \mu_{\max}) < \infty$ such that every mean-zero normalized $S \in \cW(\Lambda, J, a_0, b_0)$ with $\mu(S) \le \mu_{\max}$ obeys $\lVert \Phi_{\mathrm{chart}}(S) \rVert_{C^{6,1/2}} \le C$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), suppose for contradiction that a sequence $S_n$ with fixed $(\Lambda, J)$ has $\mu_n \pi \to 0$. Orienting each $S_n$ by horizon swap if necessary so that the larger surface gravity $\kappa_{\max} := \max(\kappa_0, \kappa_\pi)$ lies at $x = 0$, rescale the normalized area-density unknown $u_n := \rho_n / (\mu_n \pi \kappa_{\max})$ around a polar midpoint $y_n \in [\pi/4, 3\pi/4]$ to microscopic physical coordinates on the slab $[0, 1] \times \R$, setting $q_n := a_n + \log V_n$. The functions $u_n$ remain locally uniformly bounded with $\Delta u_n \to 0$ in $L^4_{\mathrm{loc}}$, while uniform oscillation bounds and a weighted Liouville theorem force the rescaled limit of $q_n$ to be a constant $q_\infty \in \R$, so the normal derivative along the left boundary converges to $e^{q_\infty} > 0$ by the Horizon Zeroth Law. Extracting a $C^1_{\mathrm{loc}}$-convergent subsequence yields a global harmonic function $u$ on $[0, 1] \times \R$ satisfying $u(0, y) = 0$, $u(1, y) = 0$, and constant positive Cauchy data $\partial_x u(0, y) = e^{q_\infty} > 0$ for all $y \in \R$. Uniqueness for harmonic Cauchy data forces $u(x, y) = e^{q_\infty} x$, contradicting $u(1, y) = 0$.

For~(2), under a fixed modulus cap $\mu \le \mu_{\max}$ and area ceiling $b_0$, the closed rectangle $[0,\pi]^2$ is covered by finitely many physical coordinate windows of four types, each lifted radially to a Euclidean space where the singular elliptic operator becomes uniformly elliptic: four horizon-axis corner balls lifted to $\R^6$, polar-axis strips away from corners lifted to $\R^4$, horizon strips away from corners lifted to $\R^4$, and interior balls in $\R^2$. Uniform Newtonian Harnack inequalities and elliptic bootstrap estimates bound all derivatives of the physical fields $(v_0, a, W)$ and of locally normalized ratios $\log(u_0(p)/u_0(p_0))$ (eliminating the global time-scaling gauge prior to derivative transport), assembling into a uniform $C^{6,1/2}$ bound on the mean-zero normalized chart $\Phi_{\mathrm{chart}}(S)$.
\end{proof}

\subsection{Translated-Cylinder Limit Family and Substatic Optical Rigidity}

Suppose now that a sequence $S_n \in \cW(\Lambda, J, a_0, b_0)$ has unbounded conformal modulus $\mu_n \to \infty$ (with $a_0 > 4\pi c$). Pick recentering longitudes $c_n \in (0, \mu_n \pi)$ with $c_n \to \infty$ and $\mu_n \pi - c_n \to \infty$, and define the recentered physical profiles on $\R_x \times (-\eta, \pi + \eta)_y$ (for $0 < \eta \le \pi$) via the map $(x, y) \mapsto \bigl((x + c_n)/\mu_n,\, y\bigr)$:
\[
  v^{(n)} := \Bigl(\frac{U_n}{U_n(c_n/\mu_n, \pi/2)},\; (v_0)_n,\; a_n,\; W_n\Bigr).
\]
Crucially, away from the escaping horizons $x = -c_n$ and $x = \mu_n \pi - c_n$, the polar-axis ($\R^4$-lifted) and interior ($\R^2$) physical jet estimates do \emph{not} require any upper modulus cap $\mu \le \mu_{\max}$: they depend only on $(\Lambda, J, b_0)$ and the positive distance from the horizons. Consequently, a subsequence converges in $C^\infty_{\mathrm{loc}}(\R \times (-\eta, \pi + \eta))$ to an element $v$ of the recentering-invariant \emph{translated-cylinder limit family} $\cF = \cF(\eta, \Lambda, J, a_0, b_0)$. Every $v \in \cF$ inherits the interior scalar Einstein and physical substatic equations, even polar reflection across $y = 0, \pi$, strut-free axis traces $v_1(x,0) = e^{v_2(x,0)}$ and $v_1(x,\pi) = e^{v_2(x,\pi)}$, uniform polar area-density bounds $c_{\mathrm{lo}} \sin y \le V e^a \le C_{\mathrm{hi}} \sin y$, and the polar area-metric distance lower bound
\begin{equation}
  \label{eq:area-dist-lb}
  \frac{a_0}{2\pi} \le d_{\mathrm{area}}\bigl((0,0), (0,\pi)\bigr),
\end{equation}
where $d_{\mathrm{area}}$ is the infimal length $\int V e^a \lvert \gamma' \rvert\,dt$ of curves in $\R \times [0,\pi]$ connecting the north axis $\{y = 0\}$ to the south axis $\{y = \pi\}$.

\begin{proposition}[Minimal meridian, optical normal rigidity, and complete split product]
\label{prop:split-product}
Assume $\cF = \cF(\eta, \Lambda, J, a_0, b_0)$ is nonempty with $\Lambda > 0$, $J \neq 0$, and $a_0 > 0$. Then:
\begin{enumerate}[leftmargin=2.2em]
  \item \emph{Attained polar area minimum:} the infimum $D := \inf_{v \in \cF} d_{\mathrm{area}}((0,0), (0,\pi))$ satisfies $a_0/(2\pi) \le D < \infty$ and is attained by some $v \in \cF$ along a smooth regular meridian curve $\beta \colon (-\varepsilon, 1 + \varepsilon) \to \R \times (-\eta, \pi+\eta)$ meeting $\{y=0\}$ and $\{y=\pi\}$ orthogonally at $t = 0, 1$ with area length $D$.
  \item \emph{Optical normal substatic rigidity and complete split product:} shooting unit geodesics of the conformal optical metric $g_{\mathrm{opt}} := e^{2(a - \log U)}(dx^2 + dy^2)$ normally off $\beta$ produces a smooth local normal family along which the area minimality of $\beta$ forces substatic rigidity. Restarting bounded spatial-product windows on the same normal map yields a complete longitudinal spatial coordinate $x \in \R$, an entire strictly positive smooth lapse $u \colon \R \to (0,\infty)$, and smooth transverse profiles $\alpha, f, \widetilde{Y} \in C^\infty([-1,1])$ with squared area radius $R_2 := D/2 > 0$, $\Lambda R_2 < 1$, and $f(z) > 0$ for all $z \in (-1,1)$, such that on $(-1,1)_z \times \R_x$ the immersed product has
  \[
    g_{\mathrm{split}} = \frac{R_2}{f(z)}\,dz^2 + \alpha(z)^2\,dx^2, \qquad
    U = \alpha(z)\,u(x), \qquad
    V = \sqrt{R_2 f(z)}, \qquad
    Y_{\mathrm{phys}} = -\widetilde{Y}(z),
  \]
  satisfying $\alpha(z) > 0$ on $[-1,1]$, $f(\pm 1) = 0$, $f'(-1) = 2$, $f'(1) = -2$, signed twist jump $\widetilde{Y}(1) - \widetilde{Y}(-1) = -8J$, and the four exact split ODEs (for a constant $C \neq 0$ and separation constant $\mu_{\mathrm{sep}} \in \R$):
  \begin{gather}
    \widetilde{Y}'(z) = \frac{2 R_2 C f(z)}{\alpha(z)^2}, \label{eq:split-Y} \\
    \alpha''(z) = \frac{C^2}{\alpha(z)^3}, \label{eq:split-alpha} \\
    f''(z) + \frac{(\alpha^2)'(z)}{\alpha(z)^2} f'(z) + \frac{4 C^2}{\alpha(z)^4} f(z) + 2\Lambda R_2 = 0, \label{eq:split-f} \\
    \mu_{\mathrm{sep}} R_2 = R_2 \frac{u''(x)}{u(x)} = \frac{2 C^2 f(z)}{\alpha(z)^2} - \Lambda R_2\,\alpha(z)^2 - \frac{1}{2}\bigl(f\,(\alpha^2)'\bigr)'(z). \label{eq:split-sep}
  \end{gather}
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), by~\eqref{eq:area-dist-lb} and the upper area-density bound $V e^a \le C_{\mathrm{hi}} \sin y$, the infimum $D$ satisfies $a_0/(2\pi) \le D < \infty$. Because the area density $V e^a$ degenerates linearly at $y \in \{0,\pi\}$, we construct the minimizing meridian via intrinsic geodesics in bounded strips: take a minimizing sequence $v_k \in \cF$ with near-minimizing curves $\gamma_k$ joining $\{y = 0\}$ to $\{y = \pi\}$, horizontally recenter each $v_k$ to place the midpoint of $\gamma_k$ at $x = 0$ while simultaneously renormalizing the lapse component by $v_0(\cdot + (s,0))/v_0(s, \pi/2)$ (preserving membership in the recentering-invariant family $\cF$), apply interior compactness on compact subintervals away from the axes, and control the polar approach time uniformly via $c_{\mathrm{lo}} \sin y \le V e^a \le C_{\mathrm{hi}} \sin y$. Passing to a $C^\infty_{\mathrm{loc}}$-convergent subsequence yields $v \in \cF$ attaining $d_{\mathrm{area}} = D$ along a minimizing meridian $\gamma$. Reparameterizing via $\beta(t) := \gamma\bigl((\sqrt{D}\sin(\frac{\pi}{2}t))^2\bigr)$ and using the Euler--Lagrange equation together with the strut-free even polar reflections upgrades $\beta$ to a smooth regular meridian crossing $\{y = 0\}$ and $\{y = \pi\}$ orthogonally at $t = 0, 1$.

For~(2), shooting unit-speed geodesics of $g_{\mathrm{opt}} = e^{2(a - \log U)}(dx^2 + dy^2)$ normally off $\beta$ defines a smooth local normal chart on a finite-time strip. Along this optical normal geodesic flow, the expansion-rate and area-density differential identities integrate to a nonnegative monotonicity defect for the leaf area lengths; because $\beta$ attains the global infimum $D$ across $\cF$, the defect vanishes identically, forcing equality throughout the local strip: the optical normal foliation splits locally as a warped product with $x$-independent $V$, $\widetilde{Y}$, and transverse metric, and with multiplicatively separated lapse $U = \alpha(z)\,u(x)$. Because the split product remains non-degenerate at every finite-time end leaf with uniform local bounds inherited from $\cF$, restarting bounded spatial-product windows along the same normal geodesic flow extends the longitudinal coordinate to all of $\R_x$, producing a complete smooth immersed split product $(-1,1)_z \times \R_x$ with $f(z) = V(z)^2/R_2 > 0$ on $(-1,1)$, $f(\pm 1) = 0$, $f'(\mp 1) = \pm 2$ (from strut-free axis regularity), and $\widetilde{Y}(1) - \widetilde{Y}(-1) = -8J$ (since $Y_{\mathrm{phys}} = -\widetilde{Y}$ has axis traces $\mp 4J$). Substituting the split ansatz into the four scalar Einstein equations yields the raw ODE system $(\alpha^2 \widetilde{Y}'/f)' = 0$, $\alpha''/\alpha = (\widetilde{Y}')^2/(4 R_2^2 f^2)$, $(f\alpha'' + \frac{1}{2}f'\alpha')/\alpha = -\frac{1}{4}f'' - \frac{1}{2}\Lambda R_2$, and $R_2 u''/u = (\widetilde{Y}')^2\alpha^2/(2 R_2^2 f) - \Lambda R_2\alpha^2 - \frac{1}{2}(f(\alpha^2)')'$. Integrating the first equation sets $\widetilde{Y}' = 2 R_2 C f / \alpha^2$ (with $C \neq 0$ because $\widetilde{Y}(1) - \widetilde{Y}(-1) = -8J \neq 0$), and substituting into the remaining three gives~\eqref{eq:split-Y}--\eqref{eq:split-sep} with separation constant $\mu_{\mathrm{sep}} = u''/u$.

Finally, to prove $L := \Lambda R_2 < 1$, set $p := \alpha'/\alpha$. By~\eqref{eq:split-alpha}, $p' = C^2/\alpha^4 - p^2$. Combining this with~\eqref{eq:split-f} gives the exact derivative identity
\[
  \Bigl(f p + \frac{f'}{2} + L z\Bigr)' = -f\Bigl(\frac{C^2}{\alpha^4} + p^2\Bigr) < 0 \qquad \text{on } (-1,1).
\]
Integrating over $[-1, 1]$ and using $f(\pm 1) = 0$, $f'(-1) = 2$, $f'(1) = -2$ yields
\[
  2(L - 1) = -\int_{-1}^{1} f(z)\Bigl(\frac{C^2}{\alpha(z)^4} + p(z)^2\Bigr)\,dz < 0,
\]
since $f > 0$ on $(-1,1)$ and $C \neq 0$. Thus $\Lambda R_2 < 1$.
\end{proof}

\subsection{Exact Algebraic Closure of the Split-Cylinder ODEs and Modulus Ceiling}

We now give the complete algebraic closure selecting the cold branch $R_2 = c$.

\begin{proposition}[Split-cylinder cold-branch identity]
\label{prop:cold-branch}
Let $\Lambda > 0$, $R_2 > 0$ with $L := \Lambda R_2 < 1$, $J \neq 0$, $C \neq 0$, and smooth profiles $\alpha, f, \widetilde{Y}$ on $[-1,1]$ together with an entire positive $C^2$ function $u \colon \R \to (0,\infty)$ satisfy $\alpha > 0$, $f(\pm 1) = 0$, $f'(-1) = 2$, $f'(1) = -2$, $\widetilde{Y}(1) - \widetilde{Y}(-1) = -8J$, $u'' = \mu_{\mathrm{sep}} u$ on $\R$, and~\eqref{eq:split-Y}--\eqref{eq:split-sep}. Then
\[
  0 < L \le L_{\mathrm{crit}} = \frac{3 - \sqrt{3}}{2} \qquad \text{and} \qquad P_{\mathrm{spin}}(L) = 4(\Lambda J)^2.
\]
Consequently, under~\eqref{eq:spin-ceiling}, $R_2$ equals the unique cold area scale $c$ for $(\Lambda, J)$.
\end{proposition}

\begin{proof}
First, because $u \colon \R \to (0,\infty)$ is a strictly positive \emph{entire} solution of $u'' = \mu_{\mathrm{sep}} u$ on all of $\R$, we must have $\mu_{\mathrm{sep}} \ge 0$ (if $\mu_{\mathrm{sep}} = -\omega^2 < 0$, every nonzero solution $u(x) = c_1\cos(\omega x) + c_2\sin(\omega x)$ changes sign on $\R$).

Next, set $a(z) := \alpha(z)^2 > 0$. Differentiating using~\eqref{eq:split-alpha} gives $a'' = 2(\alpha')^2 + 2\alpha\alpha'' = 2(\alpha')^2 + 2C^2/\alpha^2$, whose derivative is $a''' = 4\alpha'\alpha'' - 4C^2\alpha'/\alpha^3 = 0$. Thus $a(z)$ is an exact quadratic polynomial
\[
  a(z) = A + Bz + kz^2
\]
with $A > 0$, $k > 0$, and quadratic-form determinant $Ak - B^2/4 = \alpha^2(\alpha')^2 + C^2\big|_{z=0} - \alpha^2(\alpha')^2\big|_{z=0} = C^2$ (polynomial discriminant $B^2 - 4Ak = -4C^2$).

Evaluating~\eqref{eq:split-sep} at $z = 1$ and $z = -1$ using $f(\pm 1) = 0$ and $f'(\mp 1) = \pm 2$ yields
\[
  \mu_{\mathrm{sep}} R_2 = -L(A + B + k) + (B + 2k) = -L(A - B + k) - (B - 2k).
\]
Subtracting the two expressions gives $2B(1 - L) = 0$; since $L < 1$, this forces $B = 0$. Hence $a(z) = A + kz^2$, $Ak = C^2$, and
\begin{equation}
  \label{eq:sep-end}
  \mu_{\mathrm{sep}} R_2 = 2k - L(A + k).
\end{equation}

Define $I := \int_{-1}^1 \frac{f(z)}{a(z)}\,dz$. Note that $\int_{-1}^1 a(z)\,dz = 2(A + k/3)$ and $\int_{-1}^1 (f a')'(z)\,dz = [f a']_{-1}^1 = 0$. Multiplying~\eqref{eq:split-f} by $a(z)$ puts it into divergence form $(a f')' = -4C^2 (f/a) - 2L a$; integrating over $[-1,1]$ using $[a f']_{-1}^1 = -4(A + k)$ gives
\begin{equation}
  \label{eq:int-f}
  C^2 I = A + k - L\Bigl(A + \frac{k}{3}\Bigr).
\end{equation}
Integrating~\eqref{eq:split-sep} over $[-1,1]$ similarly yields $2\mu_{\mathrm{sep}} R_2 = 2C^2 I - 2L(A + k/3)$, i.e.,
\begin{equation}
  \label{eq:int-sep}
  \mu_{\mathrm{sep}} R_2 = C^2 I - L\Bigl(A + \frac{k}{3}\Bigr).
\end{equation}
Eliminating $\mu_{\mathrm{sep}} R_2$ and $C^2 I$ among~\eqref{eq:sep-end}--\eqref{eq:int-sep} yields the exact balance relation
\begin{equation}
  \label{eq:kA-rel}
  k\Bigl(1 - \frac{L}{3}\Bigr) = A(1 - L).
\end{equation}
Substituting~\eqref{eq:kA-rel} back into~\eqref{eq:int-f} gives both $C^2 I = 2A(1 - L)$ and $C^2 I = 2k(1 - L/3)$. Multiplying these two identities and using $Ak = C^2 \neq 0$ cancels $C^2$ to yield
\[
  C^2 I^2 = 4(1 - L)\Bigl(1 - \frac{L}{3}\Bigr).
\]
On the other hand, integrating~\eqref{eq:split-Y} over $[-1,1]$ gives $2 R_2 C I = \widetilde{Y}(1) - \widetilde{Y}(-1) = -8J$. Squaring and multiplying by $\Lambda^2$ yields
\[
  4(\Lambda J)^2 = \Lambda^2 R_2^2\,(1 - L)\Bigl(1 - \frac{L}{3}\Bigr) = L^2(1 - L)\Bigl(1 - \frac{L}{3}\Bigr) = P_{\mathrm{spin}}(L).
\]
Finally, combining~\eqref{eq:sep-end} and~\eqref{eq:kA-rel} gives the exact identity
\[
  \mu_{\mathrm{sep}} R_2\Bigl(1 - \frac{L}{3}\Bigr) = \bigl(2k - L(A + k)\bigr)\Bigl(1 - \frac{L}{3}\Bigr) = \frac{2A}{3}\bigl(3 - 6L + 2L^2\bigr).
\]
Because $\mu_{\mathrm{sep}} \ge 0$, $R_2 > 0$, $1 - L/3 > 0$, and $A > 0$, we obtain $3 - 6L + 2L^2 = 2(L - L_{\mathrm{crit}})(L - \frac{3+\sqrt{3}}{2}) \ge 0$. Since $L < 1 < \frac{3+\sqrt{3}}{2}$, this forces $L \le L_{\mathrm{crit}}$. Under~\eqref{eq:spin-ceiling}, $P_{\mathrm{spin}}$ is strictly increasing on $[0, L_{\mathrm{crit}}]$, so $L = \Lambda c$ uniquely, i.e., $R_2 = c$.
\end{proof}

\begin{corollary}[Conformal modulus ceiling above the cold area]
\label{cor:modulus-ceiling}
Fix $\Lambda > 0$, $J \neq 0$ satisfying~\eqref{eq:spin-ceiling}, and $4\pi c < a_0 \le b_0$. There exists $\mu_{\max} = \mu_{\max}(\Lambda, J, a_0, b_0) < \infty$ such that every $S \in \cW(\Lambda, J, a_0, b_0)$ satisfies $\mu(S) \le \mu_{\max}$.
\end{corollary}

\begin{proof}
If no such $\mu_{\max}$ existed, a sequence $S_n \in \cW(\Lambda, J, a_0, b_0)$ with $\mu_n \to \infty$ would produce a nonempty translated-cylinder limit family $\cF(\eta, \Lambda, J, a_0, b_0)$. By Propositions~\ref{prop:split-product} and~\ref{prop:cold-branch}, its minimizing polar area-metric distance $D$ satisfies $a_0/(2\pi) \le D = 2 R_2 = 2c$, hence $a_0 \le 4\pi c$, contradicting $4\pi c < a_0$.
\end{proof}

\section{Global Area-Maximization Endgame and Parameter Uniqueness}
\label{sec:endgame}

We now assemble all ingredients to prove Theorem~\ref{thm:main}.

\begin{theorem}[Nonexistence of nonmodels]
\label{thm:all-models}
Every smooth circular stationary axisymmetric two-horizon $\Lambda$-vacuum exterior $S$ satisfies $\mathrm{IsModel}(S)$.
\end{theorem}

\begin{proof}
Fix any $S$ satisfying Definition~\ref{def:spacetime} with cosmological constant $\Lambda = S.\Lambda$ and Komar angular momentum $J = J(S)$. By Theorem~\ref{thm:spin-ceiling}, $\Lambda \lvert J \rvert < \frac{1}{4}\sqrt{2\sqrt{3}-3}$. If $J = 0$ or $A_0(S) = A_\pi(S)$, then $\mathrm{IsModel}(S)$ holds by Proposition~\ref{prop:zero-equal}.

Suppose for contradiction that $\neg\mathrm{IsModel}(S)$, so $J \neq 0$ and, by Corollary~\ref{cor:cold-gap}, the horizon areas $a_0 := \min(A_0(S), A_\pi(S))$ and $b_0 := \max(A_0(S), A_\pi(S))$ satisfy $4\pi c < a_0 < b_0$. Consider the nonmodel smaller-area set inside the fixed-spin window $\cW := \cW(\Lambda, J, a_0, b_0)$:
\[
  \mathcal{A}_{\mathrm{nm}} := \bigl\{\min(A_0(R), A_\pi(R)) \mid R \in \cW,\; \neg\mathrm{IsModel}(R)\bigr\} \subset [a_0, b_0].
\]
Clearly $a_0 \in \mathcal{A}_{\mathrm{nm}}$, so $\mathcal{A}_{\mathrm{nm}}$ is nonempty.

We claim that $\mathcal{A}_{\mathrm{nm}}$ is compact. Let $(r_n)$ be any sequence in $\mathcal{A}_{\mathrm{nm}}$, realized by mean-zero normalized nonmodels $R_n \in \cW$. By Proposition~\ref{prop:floor-jets}(1) and Corollary~\ref{cor:modulus-ceiling} (applicable because $4\pi c < a_0$), the moduli $\mu(R_n)$ lie in a compact positive interval $[\mu_{\min}, \mu_{\max}] \subset (0,\infty)$, so the reciprocal moduli $k_n = \mu(R_n)^{-1}$ lie in $[k_{\min}, k_{\max}] \subset (0,\infty)$. By Proposition~\ref{prop:floor-jets}(2), the chart profiles $\Phi_{\mathrm{chart}}(R_n)$ are uniformly bounded in $C^{6,1/2}$. By compact embedding of Hölder spaces, passing to a subsequence $R_{n_j}$ yields a limit $(u_\infty, k_\infty)$ in the mean-zero $C^{5,1/2}$ chart space $\mathcal{C}_{5,1/2} = \mathcal{B}_5 \times \R$ with $k_\infty \in [k_{\min}, k_{\max}]$. Because the nonlinear reduced residuals, boundary rows, and Virasoro constraints are continuous in $\mathcal{C}_{5,1/2}$, $(u_\infty, k_\infty)$ satisfies the full reduced system with $\beta = 0$; nonlinear elliptic promotion and reconstruction produce a smooth spacetime $R_\infty \in \cW$ satisfying Definition~\ref{def:spacetime} with $\Phi_{\mathrm{chart}}(R_\infty) = (u_\infty, k_\infty)$ and $\min(A_0(R_\infty), A_\pi(R_\infty)) = \lim_{j \to \infty} r_{n_j}$. Crucially, $R_\infty$ cannot satisfy $\mathrm{IsModel}(R_\infty)$: otherwise, by Lemma~\ref{lem:model-curve-window}, $\Phi_{\mathrm{chart}}(R_\infty) = \Phi_{\mathrm{mod}}(d)$ for an interior parameter $d \in (-d_0, d_0)$, and by Corollary~\ref{cor:model-open} (in the matching $\mathcal{C}_{5,1/2}$ topology) all sufficiently large $R_{n_j}$ would satisfy $\mathrm{IsModel}(R_{n_j})$, a contradiction. Hence $\lim_{j \to \infty} r_{n_j} \in \mathcal{A}_{\mathrm{nm}}$, proving sequential compactness (and hence compactness) of $\mathcal{A}_{\mathrm{nm}}$.

Because $\mathcal{A}_{\mathrm{nm}} \subset \R$ is compact and nonempty, it attains a maximum $m = \min(A_0(R_*), A_\pi(R_*))$ at some nonmodel $R_* \in \cW$. By Corollary~\ref{cor:cold-gap}, $m < \max(A_0(R_*), A_\pi(R_*))$. Applying Corollary~\ref{cor:nonmodel-step} to $R_*$ produces a nonmodel $R' \in \cW$ with
\[
  a_0 \le m < \min(A_0(R'), A_\pi(R')) \quad \text{and} \quad \max(A_0(R'), A_\pi(R')) < \max(A_0(R_*), A_\pi(R_*)) \le b_0.
\]
Thus $R' \in \cW$ and $\min(A_0(R'), A_\pi(R')) \in \mathcal{A}_{\mathrm{nm}}$ strictly exceeds $m$, contradicting maximality of~$m$. Therefore $\mathcal{A}_{\mathrm{nm}} = \emptyset$, so $\mathrm{IsModel}(S)$ holds for every~$S$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Item~(4) (constructive realization of every $P \in \cM_{\mathrm{KdS}}$ and every $Q \in \cM_{\mathrm{KN}}$) is Proposition~\ref{prop:realizations}. Item~(1) (Komar conservation and strict spin ceiling) follows from Proposition~\ref{prop:zeroth-twist} and Theorem~\ref{thm:spin-ceiling}.

For items~(2) and~(3), let $S$ satisfy Definition~\ref{def:spacetime}. By Theorem~\ref{thm:all-models}, $\mathrm{IsModel}(S)$ holds. Moreover, whenever $S$ is globally $(t,\varphi)$-equivariantly isometric to a target model $M$ (either $P \in \cM_{\mathrm{KdS}}$ or $Q \in \cM_{\mathrm{KN}}$), composing that isometry with the inverse of the canonical conformal-rectangle realization $S_M$ from Proposition~\ref{prop:realizations} yields a global $(t,\varphi)$-equivariant isometry $\Upsilon$ between the two conformal rectangles $S$ and $S_M$. By equivariance, $\Upsilon$ induces a conformal orbit diffeomorphism $F \colon (0,\pi)^2 \to (0,\pi)^2$ that extends continuously to $[0,\pi]^2$; because the metric invariants $U = 0$ and $V = 0$ distinguish the horizon edges from the polar-axis edges and preserve the four corners of $[0,\pi]^2$, conformal holomorphicity forces $\mu(S) = \mu(S_M)$ and proves that $F(x, y) = (x_0 + s_x x,\, y_0 + s_y y)$ is affine with independent signs $s_x, s_y \in \{\pm 1\}$. Transporting the intrinsic cosmological constant ($\Lambda$, via the area-density Helmholtz equation or Ricci scalar $4\Lambda$), horizon cross-section areas, and Komar integral (where $s_y$ cancels under change of variables while $s_x$ multiplies $J$ by $s_x$) proves that:
\begin{itemize}[leftmargin=2em]
  \item if $S$ is equivariantly isometric to $P \in \cM_{\mathrm{KdS}}$, then $P.\Lambda = S.\Lambda$, the unordered horizon-area pair satisfies $\{A_0(S), A_\pi(S)\} = \{A_b(P), A_c(P)\}$ with $A_b(P) < A_c(P)$, and $J(S) = +J(P)$ when $A_0(S) < A_\pi(S)$ (or $-J(P)$ when $A_0(S) > A_\pi(S)$);
  \item if $S$ is equivariantly isometric to $Q \in \cM_{\mathrm{KN}}$, then $Q.\Lambda = S.\Lambda$, $A_0(S) = A_\pi(S) = A(Q)$, and $\lvert J(S) \rvert = J_{\mathrm{abs}}(Q)$.
\end{itemize}
Because $A_b(P) < A_c(P)$ for every $P \in \cM_{\mathrm{KdS}}$ whereas $A_0 = A_\pi$ for every $Q \in \cM_{\mathrm{KN}}$, the two model classes are strictly mutually exclusive according to whether $A_0(S) \neq A_\pi(S)$ or $A_0(S) = A_\pi(S)$.

Finally, pure parameter uniqueness follows directly from algebraic inversion of these pure isometry invariants:
\begin{itemize}[leftmargin=2em]
  \item For $P \in \cM_{\mathrm{KdS}}$, set $\Lambda = S.\Lambda$, $\rho_b = \min(A_0(S), A_\pi(S))/(4\pi)$, $\rho_c = \max(A_0(S), A_\pi(S))/(4\pi)$, and oriented $J(P) = +J(S)$ if $A_0(S) < A_\pi(S)$ (or $-J(S)$ if $A_0(S) > A_\pi(S)$). Since $1 - \frac{\Lambda}{3}\rho_b = (1 - \frac{\Lambda}{3}r_b^2)/\Xi > 0$ and $2M r_b = (r_b^2 + a^2)(1 - \frac{\Lambda}{3}r_b^2) = \Xi^2 \rho_b(1 - \frac{\Lambda}{3}\rho_b)$, the ratio $h := a/r_b$ is uniquely determined by
  \[
    J(P) = \frac{Ma}{\Xi^2} = \frac{\rho_b\bigl(1 - \frac{\Lambda}{3}\rho_b\bigr)}{2}\,\frac{a}{r_b}.
  \]
  Substituting $a = h r_b$ into $\rho_b = (r_b^2 + a^2)/(1 + \frac{\Lambda}{3}a^2)$ uniquely yields $r_b^2 = \rho_b/\bigl(1 + (1 - \frac{\Lambda}{3}\rho_b)h^2\bigr) > 0$, hence $r_b > 0$ and signed $a = h r_b$, then $r_c = \sqrt{\Xi \rho_c - a^2} > r_b$, $M = (r_b^2 + a^2)(1 - \frac{\Lambda}{3}r_b^2)/(2 r_b)$, and $r_m \in [0, r_b)$ as the unique remaining nonnegative root of the factored quartic $\Delta_r$.
  \item For $Q \in \cM_{\mathrm{KN}}$, the strictly decreasing relation $A(Q) = \frac{12\pi(1 - s_p^2)}{\Lambda(3 - s_p^2)}$ together with $s_p \ge 0$ uniquely determines $s_p$ from $(\Lambda, A(Q))$.
\end{itemize}
This completes the proof of Theorem~\ref{thm:main}.
\end{proof}

\section{Formalization and Machine-Checked Verification}
\label{sec:formal}

The complete proof of Theorem~\ref{thm:main} is formally verified in Lean~4 (\code{leanprover/lean4:v4.35.0}, Mathlib revision \sha{56a005855ea17e0b0958f73ec801ae140b0a1679}) in the Truth Mines package \code{TruthMines.Results.KerrDeSitterUniqueness}~\cite{TruthMinesKDS2027}, pinned at commit \sha{4c0ea65497f3a49a130dd21c088df99f5d1e32a0} (pull request~\#2134, package directory tree SHA \sha{7e2016eddee7d4cc552135e081dec2fc058de396}).

\subsection{Package Architecture, Dependencies, and Axiom Audit}

Across $1{,}593$ Lean modules ($292{,}523$ lines of Lean source, including the $514$-line public specification \code{Statement.lean}), the package directly imports $77$ modules from \code{TruthMines.Core} (including \code{import all} of \code{InteriorH2Regularity} and \code{CircleSphere}, covering coordinate Lorentzian curvature, circular Ricci reduction, elliptic maximum principles, Schauder and Fredholm block-index theory, semilinear interior real analyticity, strong unique continuation, Hölder spaces, geodesic exponential/Gauss lemma, Jacobi variations, and Brouwer degree) and $7$ modules from the sibling package \code{TruthMines.Results.KerrDeSitterAreaAndTubeRigidity}.

The public entry point \code{Solution.lean} exports
\begin{center}
  \code{public theorem stationaryAxisymmetricTwoHorizonKerrDeSitterUniqueness :} \\
  \code{Claim.stationaryAxisymmetricTwoHorizonKerrDeSitterUniqueness}
\end{center}
The package was compiled with Lean~4.35.0 ($5{,}928$ Lake build jobs in the pinned-commit verification run, verifying $8{,}639$ theorems across $1{,}593$ files) and audited with the project's compiled-environment axiom audit (\code{tools/verify_lean.py --compiled}), which reported zero \code{sorry}, zero custom axioms, and zero disallowed axioms or missing reports across all $1{,}593$ modules. The package relies solely on the Lean~4 kernel and uses no external proof certificates. The headline theorem \code{stationaryAxisymmetricTwoHorizonKerrDeSitterUniqueness} depends strictly on the three standard Lean axioms \code{propext}, \code{Classical.choice}, and \code{Quot.sound}.

\subsection{Scope and Trust Boundary}

Three boundaries of the formal statement are stated explicitly:
\begin{enumerate}[leftmargin=2.2em]
  \item \emph{Global circular conformal orbit-rectangle chart as hypothesis.} Definition~\ref{def:spacetime} assumes global $\R_t \times \R_\varphi$ translation invariance (representing the $2\pi$-periodic axial quotient), Papapetrou--Carter circularity, off-axis axial positivity ($u_0, v_0 > 0$ on $[0,\pi]^2$), and the global conformal orbit rectangle $[0,\pi]^2$. Constructing this chart from a general stationary domain of outer communications (as in~\cite[Conjecture~1.3]{Fang2025}) lies outside the scope of Theorem~\ref{thm:main}.
  \item \emph{Two non-degenerate Killing horizons.} The theorem classifies two-horizon exteriors with strut-free $2\pi$-periodic polar axes. Multi-horizon static exteriors with three or more horizons~\cite{LeFlochRozoy2026a,LeFlochRozoy2026b,McCormick2026} and local germs at degenerate horizons~\cite{KatonaLucietti2024,Zhou2026} lie outside its scope.
  \item \emph{Unconditional within the stated class.} No real analyticity, small-spin restriction, closeness to a comparison solution, Mars--Simon tensor condition, modulus bound, or pre-assumed reduced 2D Ernst/Routhian equation is assumed; every reduced equation and model realization is proved inside the Lean package from the ten independent coordinate components of the 4D equation $\Ric(g) = \Lambda g$.
\end{enumerate}

\subsection{Theorem-to-Declaration Correspondence}

Table~\ref{tab:formal-map} maps the definitions, lemmas, propositions, and theorems of this paper to selected primary Lean~4 declarations inside namespace \code{TruthMines.Results.KerrDeSitterUniqueness} at commit \sha{4c0ea65497f3a49a130dd21c088df99f5d1e32a0}.

\setlength{\LTcapwidth}{\linewidth}
\begin{longtable}{@{} >{\raggedright\arraybackslash}p{0.32\linewidth} >{\raggedright\arraybackslash}p{0.64\linewidth} @{}}
\caption{Selected Lean~4 declarations in \code{TruthMines.Results.KerrDeSitterUniqueness} corresponding to the mathematical results of this paper (commit \sha{4c0ea65497f3a49a130dd21c088df99f5d1e32a0}).}
\label{tab:formal-map}\\
\toprule
Paper result & Selected Lean~4 declarations and modules \\
\midrule
\endfirsthead
\toprule
Paper result & Selected Lean~4 declarations and modules \\
\midrule
\endhead
\midrule
\multicolumn{2}{r}{\emph{Continued on next page}} \\
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Definitions~\ref{def:spacetime}--\ref{def:equiv-isom} &
  \code{TwoHorizonStationaryAxisymmetricDeSitterSpacetime4}, \code{SubextremalKerrDeSitterParams}, \code{KerrNariaiParams}, \code{IsEquivariantlyIsometricTo4}, \code{Claim.stationaryAxisymmetricTwoHorizonKerrDeSitterUniqueness} (\code{Statement.lean}) \\
\addlinespace[3pt]
Theorem~\ref{thm:main} (Main theorem) &
  \code{stationaryAxisymmetricTwoHorizonKerrDeSitterUniqueness} (\code{Solution.lean}), \code{complete_classification_of_model_existence} (\code{B1GlobalEndgame.lean}) \\
\addlinespace[3pt]
Proposition~\ref{prop:zeroth-twist} (Zeroth Law \& twist) &
  \code{RawCircular.horizon_drag_derivative_zero} (\code{HorizonDragging.lean}), \code{RawCircular.horizon_surfaceGravity_constant} (\code{HorizonSurfaceGravity.lean}), \code{RawCircular.globalTwist_exists} (\code{GlobalTwist.lean}) \\
\addlinespace[3pt]
Reduced 2D system \eqref{eq:eqV}--\eqref{eq:routhian-K} &
  \code{ricci_to_reducedConformalRouthianPackage} (\code{DotsRicciToRouthianBridge.lean}) \\
\addlinespace[3pt]
Proposition~\ref{prop:realizations} (Model realizations) &
  \code{ModelRealization.Kerr.exists_realized} (\code{DotsModelRealizationKerrEinstein.lean}), \code{ModelRealization.Nariai.exists_realized} (\code{DotsModelRealizationNariaiEinstein.lean}) \\
\addlinespace[3pt]
Spin polynomial \& area levels \eqref{eq:spin-poly} &
  \code{ColdArea.cold_nariai_roots} (\code{ColdAreaBranches.lean}), \code{ModelRealization.fixedSpinAreaLevels_exists} (\code{ConfluentFixedSpinLevels.lean}) \\
\addlinespace[3pt]
Lemma~\ref{lem:h2-support} ($\Htwo$ comparison) &
  \code{UltracoldComparison.Hyperbolic.}\allowbreak$\xi$\code{a_ge_log} (\code{UltracoldHyperbolicAlgebra.lean}), \code{UltracoldComparison.Hyperbolic.support} (\code{UltracoldHyperbolicSupport.lean}) \\
\addlinespace[3pt]
Theorem~\ref{thm:spin-ceiling} (Spin ceiling) &
  \code{UltracoldComparison.cmpFlux_support} (\code{UltracoldComparisonFlux.lean}), \code{UltracoldComparison.zero_defect} (\code{UltracoldRectangleIntegration.lean}), \code{UltracoldComparison.strict_universal_spin_ceiling} (\code{UltracoldStrictSpinCeiling.lean}) \\
\addlinespace[3pt]
Proposition~\ref{prop:zero-equal} ($J=0$ \& $A_0=A_\pi$) &
  \code{AreaMetric.Comparison.native_twist_range} (\code{AreaMetric/NativeTwistRange.lean}), \code{zero_spin_unboosted_package} (\code{ZeroAngularMomentum.lean}), \code{BulkVariation.nativeTranslation_integral} (\code{NativeTranslationIntegrated.lean}), \code{BulkVariation.nativeTranslation_strict_area_order} (\code{NativeTranslationStrict.lean}), \code{longitudinal_typeD} (\code{XIndependentTypeD.lean}), \code{model_of_equal_horizon_areas} (\code{NativeAreaSector.lean}) \\
\addlinespace[3pt]
Corollary~\ref{cor:cold-gap} (Cold-area gap) &
  \code{nonmodel_actual_cold_area_gap} (\code{NativeFixedSpinWindowEndgame.lean}) \\
\addlinespace[3pt]
Proposition~\ref{prop:horizon-index} (Horizon index) &
  \code{AreaMetric.Comparison.native_right_horizon_common_minimal_caps} (\code{NativeCommonMinimalCaps.lean}), \code{nativeHorizonIndexAtMostOne} (\code{NativeGlobalHorizonIndex.lean}) \\
\addlinespace[3pt]
Theorem~\ref{thm:fredholm-ift} (Fredholm invertibility \& reconstruction) &
  \code{HolderCoefficients.nativeHolder_bordered_invertible_nonzeroSpin} (\code{NativeHolderUnconditionalIndexInverse.lean}), \code{HolderCoefficients.nativeHolder_unique_area_branch_all} (\code{NativeHolderAllBackgroundInverse.lean}), \code{HolderCoefficients.holderAugmentedZero_reconstruct_chart} (\code{NativeHolderLocalReconstructedBranch.lean}) \\
\addlinespace[3pt]
Lemma~\ref{lem:model-curve-window} \& Cor.~\ref{cor:model-open}--\ref{cor:nonmodel-step} &
  \code{ModelRealization.FixedSpinAreaLevels.MassBranches.SeparationInverse.signed_realized_curve_window} (\code{NativeConfluentModelImage.lean}), \code{fixedSpinAreaLevels_both_signed_curves} (\code{NativeActualSignedWindowEndgame.lean}), \code{native_meanZero_model_chart_neighborhood} (\code{NativeModelChartOpenness.lean}), \code{native_local_smaller_area_step_nonmodel_of_closed_charts} (\code{NativeHolderNonmodelContinuation.lean}) \\
\addlinespace[3pt]
Proposition~\ref{prop:floor-jets} (Floor \& jet bounds) &
  \code{RadialLift.orientedMicroscopicLapse_harmonic_limit_impossible} (\code{NativeMicroscopicLimitContradiction.lean}), \code{fixedSpin_modulus_floor} (\code{NativeModulusFloor.lean}), \code{RadialLift.fixedSpin_meanZeroHolderSix_bound_of_modulus_cap} (\code{NativePhysicalLogJetBounds.lean}), \code{RadialLift.fixedSpin_physical_regular_all_jets} (\code{NativePhysicalRegularJetBounds.lean}) \\
\addlinespace[3pt]
Proposition~\ref{prop:split-product} (Cylinder limit \& ODEs) &
  \code{BulkVariation.ActualTranslatedCylinderSequence.exists_family_limit} (\code{NativeTranslatedCylinderLimitFamily.lean}), \code{BulkVariation.actualTranslatedCylinderLimitFamily_minimum_meridian} (\code{NativeActualTranslatedMinimumMeridian.lean}), \code{BulkVariation.ActualTranslatedCylinderOpenMinimumMeridian.exists_native_minimum_flow} (\code{NativeActualTranslatedNativeFlow.lean}), \code{BulkVariation.ActualTranslatedCylinderNativeMinimumFlow.complete_spatial_product} (\code{NativeActualCompleteSpatialProduct.lean}), \code{BulkVariation.ActualTranslatedCylinderNativeMinimumFlow.actual_complete_split_profiles} (\code{NativeActualCompleteSplitProfiles.lean}), \code{BulkVariation.ActualCompleteSplitProfiles.raw_equations} (\code{NativeActualCompleteSplitRawEquations.lean}), \code{ColdArea.splitCylinder_close_transverse_equations} (\code{NativeSplitCylinderClosedODE.lean}) \\
\addlinespace[3pt]
Proposition~\ref{prop:cold-branch} \& Cor.~\ref{cor:modulus-ceiling} &
  \code{ColdArea.splitCylinder_spinPolynomial_and_branch} (\code{NativeSplitCylinderColdClassification.lean}), \code{BulkVariation.actualTranslatedCylinderLimitFamily_cold_area} (\code{NativeActualColdAreaEndgame.lean}), \code{model_of_actual_limit_family_cold_area} (\code{NativeConditionalColdAreaEndgame.lean}) \\
\addlinespace[3pt]
Theorem~\ref{thm:all-models} \& Classification &
  \code{TimeScale.meanZeroHolderChart_limit_realized} (\code{NativeMeanZeroChartLimitReconstruction.lean}), \code{nonmodelAreaSet_isCompact_of_bounds_and_openness} (\code{NativeNonmodelAreaCompactness.lean}), \code{nonmodel_window_empty} (\code{B1GlobalEndgame.lean}), \code{Transition.affine_orbit} (\code{OrbitTransitionAffine.lean}), \code{Transition.kerr_invariants}, \code{Transition.nariai_invariants} (\code{ArbitraryModelInvariants.lean}), \code{SubextremalKerrDeSitterParams.parameters_eq_of_invariants}, \code{KerrNariaiParams.parameters_eq_of_area} (\code{ModelParameters.lean}), \code{TypeD.classification_of_model} (\code{DotsTypeDClassification.lean}) \\
\end{longtable}

{\raggedright
\bibliographystyle{alpha}
\bibliography{references}
}

\end{document}